\documentclass[11pt,letterpaper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage[letterpaper,textwidth=6.05in,textheight=8.68in,
            hcentering,top=1.15in,headheight=15pt,headsep=17pt]{geometry}
\usepackage{microtype,booktabs,array,enumitem,fancyhdr,xcolor}
\usepackage{titlesec}
\definecolor{ink}{HTML}{132B40}
\definecolor{link}{HTML}{12505C}
\usepackage[colorlinks,linkcolor=link,citecolor=link,urlcolor=link,
            bookmarksnumbered,bookmarksopen,bookmarksopenlevel=1,
            bookmarksdepth=2,pdfdisplaydoctitle,
            pdfauthor={Saba Lepsveridze},
            pdfsubject={Metric geometry, MSC 52A21, 46B20, 52C17},
            pdfkeywords={Equilateral sets, Kusner's conjecture, Walsh analysis, Lean 4},
            pdftitle={The growth of equilateral sets in finite-dimensional lp spaces}]{hyperref}
\usepackage{bookmark}
\usepackage[nameinlink,noabbrev,capitalise]{cleveref}
\crefformat{equation}{#2\textup{(#1)}#3}
\crefmultiformat{equation}{#2\textup{(#1)}#3}{ and~#2\textup{(#1)}#3}%
  {, #2\textup{(#1)}#3}{ and~#2\textup{(#1)}#3}
\crefrangeformat{equation}{#3\textup{(#1)}#4--#5\textup{(#2)}#6}

\titleformat{\section}{\large\bfseries\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalsize\bfseries\color{ink}}{\thesubsection}{.65em}{}
\setlist{nosep,leftmargin=*,topsep=.35em}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F_2}
\newcommand{\ind}[1]{\mathbf{1}_{\{#1\}}}
\newcommand{\dd}{\mathop{}\!\mathrm d}
\newcommand{\dil}{\mathcal D}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\bits}{\operatorname{bits}}
\newcommand{\K}{\mathbb K}
\newcommand{\im}{\operatorname{im}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\e}{\mathbf e}
\newcommand{\tagsp}{\mathcal T}
\newcommand{\pairs}{\mathcal K}
\newcommand{\rd}{\mathcal R}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\freq}{\mathcal F}
\newcommand{\DD}{\mathbb D}
\newcommand{\MM}{\mathcal M}
\newcommand{\mA}{A^\sharp}
\newcommand{\mB}{B^\sharp}
\newcommand{\good}{\mathcal G}
\newcommand{\irr}{\mathcal I}
\newcommand{\test}{\mathcal J}
\newcommand{\wa}[1]{\widehat{#1}}

\begin{document}
\thispagestyle{plain}
\begin{center}
  {\LARGE\bfseries\color{ink} The growth of equilateral sets\\[3pt]
   in finite-dimensional \(\boldsymbol{\ell_p}\) spaces\par}
  \vspace{8pt}
  {\normalsize Contributed by Saba Lepsveridze\par}
\end{center}
\begin{list}{}{\setlength{\leftmargin}{1.65em}\setlength{\rightmargin}{1.65em}}
\item\small
\textbf{Abstract.}
For fixed \(1\le p<\infty\), the largest equilateral set in \(\ell_p^n\)
has order \(n\log n\) if \(4k<p<4k+2\) for some integer \(k\ge0\),
and order \(n\) otherwise. In the logarithmic ranges we match the known
upper bound by constructing at least \(c_p n\log n\) points at mutual
distance one in every sufficiently large dimension. At \(p=1\) the
coordinates can be rational. The construction places several families
of translates in the same coordinates. A Walsh expansion reduces the
distance equations to orthogonality conditions on signed measures.
We achieve orthogonality by cancelling moments at separated scales.
Both the constructions and the upper bounds are formalized in Lean.
\end{list}

\section{The growth law}\label{sec:results}

A set is \emph{equilateral} if all distances between distinct points have
the same positive value. We may rescale this distance to one. For \(n\ge1\),
write \(e_p(n)\) for the largest size of an equilateral set in
\(\ell_p^n\), the space \(\R^n\) with its usual \(p\)-norm.

\begin{theorem}[Logarithmic lower bound]\label{thm:log}
Fix \(1\le p<\infty\) and suppose that \(4k<p<4k+2\) for some
integer \(k\ge0\). There are \(c_p>0\) and \(n_p\) such that
each \(n\ge n_p\) admits a set \(A\subset\R^n\) with
\[
  |A|\ge c_p n\log n,\qquad
  \sum_{\nu=1}^n |x_\nu-y_\nu|^p=1
  \quad(x,y\in A,\ x\ne y).
\]
For \(p=1\) we may require \(A\subset\Q^n\).
\end{theorem}

\begin{corollary}\label{cor:growth}
For fixed finite \(p\ge1\), the asymptotic orders are
\[
 e_p(n)=
 \begin{cases}
  \Theta_p(n\log n), & 4k<p<4k+2,\\
  \Theta_p(n),       & 4k+2\le p\le4k+4,
 \end{cases}
 \qquad k=0,1,2,\ldots.
\]
On the closed intervals \(n+1\le e_p(n)\le(2k+1)n+1\). In
particular \(e_p(n)=n+1\) for \(2\le p\le4\). Also
\(e_\infty(n)=2^n\).
\end{corollary}

\begin{proof}
Alon and Pudl\'ak~\cite[Theorem~1.3]{AP} give the required upper bound
at \(p=1\). For \(p>1\), Ge, Xu and Zhou~\cite[Theorems~1.2 and~1.3]{GXZ}
give \(e_p(n)\le(2k+1)n+1\) on \([4k+2,4k+4]\) and
\(e_p(n)\le C_p n\log(2n)\) on \((4k,4k+2)\).
For completeness, \cref{sec:upper} proves both bounds in the
notation of this paper. To see the linear lower bound, take the coordinate unit vectors and
\((-t,\ldots,-t)\), where
\((1+t)^p+(n-1)t^p=2\). Such a \(t\in(0,1]\) exists by continuity.
Every pair has distance \(2^{1/p}\).
For the maximum norm, the vertices of the unit cube give \(2^n\) points.
Conversely, the range of each coordinate on a unit-equilateral set lies in
an interval of length one. Bisect these intervals, assigning each midpoint
to just one half. Each of the resulting \(2^n\) boxes has diameter at most
\(1/2\), so contains at most one point.
\end{proof}

\medskip
\noindent\begin{minipage}{\linewidth}
\small
\textbf{AI use and formal verification.}
OpenAI's GPT-6.2 and GPT-6.3 Astra were used to develop the mathematical
arguments, draft the manuscript and formalize the results in Lean.
Appendix~\ref{sec:lean} identifies the formal statements and explains
how their proofs were checked.
\end{minipage}

\subsection{Context and a guide to the proof}

Kusner asked whether the maximum in every dimension was \(n+1\)
for \(1<p<\infty\) and \(2n\) for \(p=1\)
\cite[Conjectures~1.1 and~1.2]{AP}.
Swanepoel~\cite{Swanepoel} gave counterexamples for \(1<p<2\).
Chalmers~\cite{Chalmers} found \(58\) points in \(\ell_5^{56}\), and
Xiong~\cite{Xiong} gave counterexamples for every finite \(p>4\).
For each such \(p\), Chalmers and Ziegler~\cite[Theorem~1]{CZexcess}
proved \(e_p(n)\ge(1+c_p)n\) for all sufficiently large \(n\), with \(c_p>0\).
The ratio \(e_p(n)/n\) can nevertheless behave quite differently at nearby
exponents. It grows like \(\log n\) at \(p=5\) and stays bounded at \(p=6\).

At \(p=1\), Chalmers and Ziegler~\cite{CZ} obtained a lower bound of order
\(n\sqrt{\log\log n}\) along a sequence of dimensions.
Swanepoel's preprint~\cite[Theorem~1]{SwanepoelOne} reports a lower
bound of \(c n\log n\) for every sufficiently large \(n\) using nested
cuts. Our construction uses Walsh expansions and treats the whole
range \(1\le p<2\). At \(p=1\), \cref{prop:rational} also gives a
rational realization of every attainable cardinality.

Why does the answer alternate? The upper bounds in \cref{sec:upper}
turn on the sign of a quadratic form on measures with prescribed
vanishing moments. Increasing the exponent by two and imposing one
more moment reverses this sign. In the closed ranges the sign yields
a linear bound by a dimension count. In the open ranges that obstruction
disappears, and we use the same form to build large examples.

To gain a factor \(h\) in the number of points per coordinate, we superimpose
\(h\) families of translates. Two families can share a Walsh frequency if the
corresponding mixed pairing vanishes. Suppose we have \(h\) mutually
orthogonal rows \(v_i\) of unit energy,
indexed by a binary space \(I\) of size \(h\). For every \(g\in I^*\) form
\[
  w_g=h^{-1/2}\sum_{i\in I}(-1)^{g(i)}\epsilon_i v_i ,
  \qquad \epsilon_i\in\{-1,1\}.
\]
The pairing of \(w_g\) with \(w_{g'}\) equals
\(h^{-1}\sum_i(-1)^{(g+g')(i)}=\ind{g=g'}\).
This calculation also works for an indefinite form. We call
\(i\) a \emph{stage} and \(g\) a \emph{marker}. Many groups of
translates may carry the same marker. The role of the field
construction is to ensure that groups with the same marker never
meet at a nonzero frequency.

The rows must come from real coordinates, and the initial frequency data
must fit in \(O_p(h)\) bits so that \(h\) can have order \(\log n\).
Below two we
cancel the mass away from zero and a signed moment of order \(p-1\).
Above four a product of scalar tables cancels several moments at once.
In both cases we control the remaining small mixed pairings by moving
atoms at the appropriate scales.

The two constructions can be read independently after
\cref{sec:distance,sec:lift}. A first reading can skip from
\cref{prop:profile} to \cref{sec:chart} to see how a collection of
rows produces points. In the higher range the corresponding interface
is the list of energy conditions in \cref{sec:aux}.

Throughout, \(p\) is fixed. All vector spaces called binary are finite
dimensional over \(\F\). For such a space \(V\) we put
\(\bits V=\dim_{\F} V=\log_2|V|\).
We use \(\log\) for the natural logarithm. All implicit constants
may depend on \(p\).

\begin{center}
\small
\renewcommand{\arraystretch}{1.13}
\begin{tabular*}{.96\linewidth}{@{\extracolsep{\fill}}l l r@{}}
\toprule
\textbf{Reading guide} & \textbf{Sections} & \textbf{Page}\\
\midrule
Shared frequencies, field lift and counting &
 \hyperref[sec:distance]{\ref*{sec:distance}--\ref*{sec:lift}} & \pageref{sec:distance}\\
Construction for \(1\le p<2\), including rational points &
 \hyperref[sec:profile]{\ref*{sec:profile}--\ref*{sec:lowcount}} & \pageref{sec:profile}\\
Construction for \(4k<p<4k+2\), \(k\ge1\) &
 \hyperref[sec:core]{\ref*{sec:core}--\ref*{sec:highcount}} & \pageref{sec:core}\\
Upper bounds by moment constraints and a trace estimate &
 \ref{sec:upper} & \pageref{sec:upper}\\
Formal statements in Lean and index of notation &
 \ref{sec:lean}, \ref{sec:index} & \pageref{sec:lean}--\pageref{sec:index}\\
\bottomrule
\end{tabular*}
\end{center}

\clearpage
\section{From translated tables to equal distances}\label{sec:distance}

Fix \(1\le p<\infty\). Write \(\mathcal A\) for the real vector space of finitely supported
signed measures on \(\R\). Let \(\delta_x\) be unit mass at \(x\).
We shall use three operations on \(\mathcal A\),
\[
 D_x=\delta_x-\delta_0,\qquad
 \dil_a\delta_x=\delta_{ax},\qquad
 Q_p(\delta_x,\delta_y)=-|x-y|^p,
\]
extending the last two maps linearly and bilinearly, respectively.
We use \(Q_p\) also on tuples, by summing the pairings in corresponding
components. Call \(Q_p(v,v)\) the \emph{energy} of \(v\). This terminology
imposes no sign condition. Two identities we will use repeatedly are
\begin{align}
 Q_p(\dil_a\mu,\dil_a\nu)&=|a|^p Q_p(\mu,\nu),\label{eq:hom}\\
 Q_p(D_x,D_y)&=|x|^p+|y|^p-|x-y|^p.\label{eq:anchor}
\end{align}
In particular \(D_0=0\), and half the energy of \(D_x-D_y\) is
\(|x-y|^p\). The choice of the origin is useful because a zero entry of
a scalar table now contributes the zero vector.

\subsection{The distance identity}

Use \(F\) for a binary \emph{frequency space} and \(F^*\) for its
physical labels. Write \(\chi_f(u)=(-1)^{u(f)}\) for \(u\in F^*\).
For a scalar table \(P\colon F^*\to\R\), its row at \(f\) is
\begin{equation}\label{eq:row}
 \mu_P(f)=\frac1{|F|}\sum_{u\in F^*}\chi_f(u)D_{P(u)}.
\end{equation}
We often use several tables \(P_c\), calling each component a
\emph{channel}. Write \(\mu(f)=(\mu_{P_c}(f))_c\).
A group of points will consist of the translates indexed by \(u\in F^*\).
Different groups use different linear maps into the same frequency space.

\begin{lemma}[Shared frequencies]\label{lem:distance}
For each group \(a\) let \(J_a\colon F\to V\) be a binary linear
injection. Give \((a,u)\) the coordinates
\begin{equation}\label{eq:physical}
 |V|^{-1/p}P_c(z\circ J_a+u),\qquad c\ \text{a channel},\ z\in V^*.
\end{equation}
Put \(d(f)=Q_p(\mu(f),\mu(f))\) for \(f\ne0\) and \(d(0)=0\).
The \(p\)-th power of the distance between \((a,u)\) and \((b,v)\) is
\begin{equation}\label{eq:distance}
 \sum_{f\in F}d(f)-
 \sum_{\substack{f,f'\ne0\\J_af=J_bf'}}
      \chi_f(u)\chi_{f'}(v) Q_p(\mu(f),\mu(f')) .
\end{equation}
\end{lemma}

\begin{proof}
The sum of a nontrivial character is zero, as translating by a point
where its value is \(-1\) changes the sign of the sum. This proves
both Walsh inversion and the averaging identity
\[
  D_{P_c(u)}=\sum_f\chi_f(u)\mu_{P_c}(f),\qquad
  \E_{z\in V^*}\chi_f(z\circ J_a)\chi_{f'}(z\circ J_b)
    =\ind{J_af=J_bf'}.
\]
The factor \(|V|^{-1/p}\) in \cref{eq:physical} makes the distance
power the average over \(z\) of half the energy of the difference of
the unscaled anchored tuples. Injectivity leaves just the diagonal in
each self-pairing. The mixed term retains only shared frequencies,
and its \((0,0)\) term cancels the diagonal at zero.
\end{proof}

Suppose the mixed pairing vanishes at every nonzero shared frequency
between distinct groups. Within a group, injectivity forces \(f=f'\).
Thus the two distance powers become
\begin{equation}\label{eq:spectrum}
 \sum_{f\in F}d(f)(1-\chi_f(u-v))\quad(a=b),
 \qquad
 \sum_{f\in F}d(f)\quad(a\ne b).
\end{equation}
We call \(d\) a \emph{spectrum} realized by these coordinates.
The entries can be negative, and distinct point labels may still
coincide. The convention \(d(0)=0\) applies to the initial tables.
The operations below can produce a nonzero entry at zero, which
affects distances between groups only.

\begin{lemma}[Three operations on spectra]\label{lem:operations}
The following operations are available.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Concatenating coordinate lists adds their spectra. Multiplying
all coordinates by \(w^{1/p}\), for \(w\ge0\), multiplies the spectrum by \(w\).
\item Given a linear map \(i\colon F\to H\), a realization on \(F\)
gives one on \(H\), with the same number of coordinates, for the spectrum
\(h\mapsto\sum_{i(f)=h}d(f)\).
\item In \cref{eq:physical} each channel can replace \(V\) by its
own space \(V_c\), \(J_a\) by \(\pi_cJ_a\) and the normalizing factor
by \(|V_c|^{-1/p}\). This preserves distances if all \(\pi_cJ_a\)
are injective and
\[
 \pi_cJ_af=\pi_cJ_bf'\quad\Longrightarrow\quad J_af=J_bf'
\]
whenever \(f,f'\ne0\) and both rows of channel \(c\) are nonzero.
Here \(\pi_c\colon V\to V_c\) is linear.
\end{enumerate}
\end{lemma}
\begin{proof}
The first claim follows by summing distance powers. For the second,
use the realization at \(u\circ i\) for \(u\in H^*\).
For the third, apply \cref{lem:distance} to one channel at a time.
A newly shared pair has a zero row in that channel and contributes
nothing. All the original shared pairs remain.
\end{proof}

Part (iii) is essential when cancellation occurs only after summing
over channels. In particular, preserving just the sum of the diagonal
entries would give no information about unwanted mixed terms.

\subsection{Completing a spectrum}

\begin{lemma}[Repair and restriction]\label{lem:repair}
Let \(k\ge1\) groups realize \cref{eq:spectrum}. Suppose \(d(f)\le e(f)\)
everywhere, with strict inequality at most \(b\) times. At most \(2kb\)
extra coordinates suffice to realize \(e\). In particular, for \(T>0\),
\begin{enumerate}[label=\textup{(\roman*)}]
\item \(e\equiv T\) gives \(k|F|\) points with distance power \(|F|T\).
\item If \(F_0<F\) is a proper linear subspace and
\(e=T\ind{f\notin F_0}\), one can retain \(k|F_0|\) points with
distance power \((|F|-|F_0|)T\).
\end{enumerate}
\end{lemma}
\begin{proof}
Take a binary space \(B\) whose order is the smallest power of two at
least \(k\), and choose distinct \(b_a\in B\). For a deficit
\(w=e(f)-d(f)>0\) at \(f\), append the coordinates
\begin{equation}\label{eq:repair}
 \left(\frac{2w}{|B|}\right)^{1/p}
       \frac{\chi_f(u)\chi_{b_a}(z)}{2},\qquad z\in B^* .
\end{equation}
For different groups the signs disagree at half the labels, giving
distance power \(w\). Within one group the signs disagree everywhere
or nowhere, giving \(w(1-\chi_f(u-v))\). This also works at zero.
Since \(|B|<2k\), this proves the cost bound.

When \(e\) is constant, sum the difference character over all of \(F\).
For (ii), keep one extension to \(F\) of each linear functional on
\(F_0\) in every group. For different retained labels in a group the
difference character sums to zero over \(F\) and over \(F_0\), hence
also over the complement. The stated powers follow from \cref{eq:spectrum}.
Their positivity ensures all the points are distinct.
\end{proof}

\subsection{An example with a single deficit}\label{sec:example}

Let \(F=V\) be a binary field of order \(q\ge4\). Use one group
for each \(a\in F^\times\) and one channel for each \(c\in F^\times\),
with
\[
              J_a f=af,\qquad P_c(u)=\chi_c(u).
\]
Every group uses every frequency. Yet at \(f\ne0\) the only nonzero
component of the row is the one in channel \(f\). Indeed
\[
 D_{\chi_c(u)}=\tfrac12(D_1+D_{-1})+
                   \tfrac12\chi_c(u)(D_1-D_{-1}).
\]
When \(a\ne b\) and \(af=bf'\ne0\), we have \(f\ne f'\).
The two rows are therefore supported in different channels and
their pairing vanishes. At every nonzero frequency the energy is
\(T=Q_p(\tfrac12(D_1-D_{-1}),\tfrac12(D_1-D_{-1}))=2^{p-1}\).

Within a group the distance power for distinct labels is \(qT\).
Between groups it is only \((q-1)T\). The entire discrepancy is
the missing value \(T\) at zero. In \cref{eq:repair} take \(B=F\),
\(b_a=a\), \(f=0\) and \(w=T\). This adds \(q\) coordinates, constant
on each group, and gives \(q(q-1)\) equilateral points in
\(q(q-1)+q=q^2\) dimensions.

Here a separate channel for each frequency consumed the whole gain
from sharing. In the constructions to come, many orthogonal rows
will occupy the same channels. We will also project each channel
as in \cref{lem:operations}(iii) to reduce its coordinate cost.

\subsection{A simultaneous zero lemma}

We will prescribe many pairings at once. We use the following form
of the Poincar\'e--Miranda theorem, including the case where some face
inequalities are equalities.

\begin{lemma}\label{lem:box}
Let \(B=\prod_{i\in I}[-a_i,a_i]\) with \(I\) finite and \(a_i>0\).
If \(H\colon B\to\R^I\) is continuous and \(sH_i(x)\ge0\)
whenever \(x_i=sa_i\), \(s=\pm1\), then \(H\) has a zero in \(B\).
\end{lemma}
\begin{proof}
Project \(x-H(x)\) back into \(B\) by clipping each coordinate to
its interval. Brouwer's fixed point theorem gives a fixed point.
In an interior coordinate this forces \(H_i(x)=0\). At the upper end
it forces \(H_i(x)\le0\), and the face condition gives the reverse
inequality. The lower end is identical with signs reversed.
\end{proof}

\section{Sharing coordinates by a finite-field construction}\label{sec:lift}

We now describe the maps \(J_a\). Their purpose is to turn a desired
rule for two frequencies to meet into a necessary condition for equality
of their images. The rule can depend on a \emph{marker} \(g\), one of
\(h\) possible indices. Many groups may have the same marker, but
groups with the same marker will have disjoint nonzero images. The
distinction between groups and markers is what makes the count work.

\subsection{Recording an affine change of variables}\label{sec:aligned}

Split the frequency into \((x,z)\in X\oplus Z\). For each marker \(g\)
let \(y_g\) be an affine isomorphism from \(X\) to a common binary
space of the same dimension. We call \(y_g(x)\) the \emph{aligned word}.
We may designate \(d\) of its bits as a word \(b\), writing
\(y_g(x)=(y',b)\). Let \(t_g\colon Z\to\F^d\) be affine.
Our aim is to retain \(t_g(z)\) whenever \(b=0\). All statements with
\(d=0\) mean that only the aligned word is needed.

\begin{lemma}[Field lift]\label{lem:field}
Let \(\K\) be a field of order \(K\), a power of two, with
\[
  \log_2 K\ \ge\ \bits X+\bits Z+d^2 .
\]
There is a family of \(\kappa\) indexed binary linear injections
\[
 J_a\colon X\oplus Z\longrightarrow
         \K^2\oplus Z,\qquad
 \frac{hK^2}{8}\le\kappa|X|\le hK^2 .
\]
Each index \(a\) carries a marker \(g=g(a)\). The maps have the
following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item The last component is \(z\). The first component alone is
injective for each fixed \(a\).
\item At a nonzero image, the two field components alone determine
\(y_g(x)\). If \(b=0\), they also determine \(t_g(z)\).
\item Given \(g\) and \(z\) as well, the two field components of a
nonzero image determine both \(x\) and \(a\).
\end{enumerate}
\end{lemma}

\begin{proof}
We first encode the aligned word into an affine message of
\(D=\bits X+d^2\) bits. For \(d=0\) this is just \(y_g(x)\).
For \(d>0\), identify \(d\)-bit words with the field
\(L=\mathbb F_{2^d}\), and fix a binary basis \(e_1,\ldots,e_d\)
of \(L\). For each ordered binary basis \(U=(u_1,\ldots,u_d)\)
choose the message
\begin{equation}\label{eq:message}
 m(x,z)=
 \left(y',\, (u_j^2+b u_j)_{j=1}^d,\,
              t_g(z)+\sum_{j=1}^d e_j u_j\right).
\end{equation}
The middle entries determine \(b\). Indeed, they span the image of the
binary linear map \(T_b(u)=u^2+bu\). If \(T_b,T_{b'}\) had the same
image with \(b\ne b'\), that image would contain
\((b-b')u\) for every \(u\). This would make both maps surjective,
whereas a nonzero parameter belongs to the kernel of its own map.
Thus we recover the aligned word. If \(b=0\), taking square roots
recovers the basis and hence the additional word \(t_g(z)\).

If \(g,z\) are given, the message always determines \(U\). For
\(b\ne0\), two bases with identical middle entries have
\(u_j-u'_j=c_jb\) with \(c_j\in\F\), because \(\ker T_b=\{0,b\}\).
Comparing the last entries gives \(\sum_j c_j e_j=0\), so all \(c_j=0\).
This explains the last field element in \cref{eq:message}.

Write \(m=m_{\rm lin}+m_0\) as a linear map plus a constant. Regard
\(\K\), as a vector space, as the direct sum of the \(D\) message bits,
a copy of \(Z\), and a padding space \(P\). For each \(r\in Z\oplus P\)
and \(s\in\K^\times\), put
\begin{equation}\label{eq:lift}
 \begin{aligned}
  A&=(m_{\rm lin}(x,z),z,0), & C&=(m_0,r),\\
  J_a(x,z)&=\bigl(sA,\,s(A^2+CA),\,z\bigr),
       & a&=(g,U,r,s).
 \end{aligned}
\end{equation}
In characteristic two squaring is linear over \(\F\). At a fixed
index \(a\), the first component gives \(A\), hence \(z,m\), and
then \(x\) by the invertibility of \(y_g\). This proves (i). In
particular the first component of a nonzero image does not vanish.
Dividing the second by the first recovers \(A+C\), whose first \(D\)
bits give the message even if we discard the last component \(z\)
of the output. This proves (ii). Given \(g,z\), we can now recover
\(x,U\), recompute \(A\), and read off \(s\) and \(r\). This gives (iii).

There are \(2^{d^2}\rho_d\) choices of basis, where
\(\rho_d=\prod_{j=1}^d(1-2^{-j})\). This follows by choosing each
successive vector outside the span of its predecessors. The product
is at least \(1/4\), since the factors after the first have product
at least \(1-\sum_{j\ge2}2^{-j}=1/2\). For \(d=0\) there is one
empty basis. We have \(|Z||P|=K/2^D\), and consequently
\[
 \kappa=h\,2^{d^2}\rho_d\,|Z||P|(K-1),
 \qquad \kappa |X|=h K^2\rho_d(1-1/K).
\]
This proves the bounds.
\end{proof}

In particular, the number of available point labels is comparable to
\(h K^2|Z|\). Keeping a bounded number of channels would already give
the desired gain. In the constructions the number of channels grows,
so we will discard part of \(z\) separately in each channel.
Property (i) keeps the projected maps injective. The task in applying
\cref{lem:operations}(iii) is to recover the discarded bits from
the aligned word, the retained bits and the knowledge that the row
is nonzero.

\subsection{Two character sums}\label{sec:sums}

We record the computations used to build scalar tables. If
\(M\colon Y\to X\) is binary linear, \(a\in X\) and \(b\in Y^*\),
then
\begin{equation}\label{eq:linear-sum}
 \sum_{\alpha\in X^*,\,y\in Y}(-1)^{\alpha(My+a)+b(y)}
  = |X|\sum_{My=a}(-1)^{b(y)}.
\end{equation}
This is orthogonality in \(\alpha\). When \(M\) is invertible the
answer is \(|X|(-1)^{b(M^{-1}a)}\). One pair of bits gives the
particular identity \(\sum_{u,v}(-1)^{uv+au+bv}=2(-1)^{ab}\).

For a binary field \(L\) we identify \(L^*\) with \(L\) using the
pairing \((x,y)\mapsto\Tr(xy)\), where \(\Tr\colon L\to\F\)
is the field trace. Indeed for \(|L|=2^d\) the polynomial
\(\Tr(x)=\sum_{r=0}^{d-1}x^{2^r}\) is nonzero and has degree less
than \(|L|\). Multiplication by any nonzero element permutes \(L\).
The same identification works with any fixed nonzero binary functional
in place of \(\Tr\). The trace has the additional property
\(\Tr(x^2)=\Tr(x)\). In particular, on a punctured line of slope
\(s\in L\), for \(e\in\F\) we have
\begin{equation}\label{eq:line}
 \sum_{t\in L^\times}(-1)^{\Tr(At+Bst+est^2)}
    = |L|\ind{A+sB+e\sqrt{s}=0}-1.
\end{equation}
Here \(\sqrt{s}\) is unique since squaring permutes \(L\).
Use \(\Tr(st^2)=\Tr(\sqrt{s}\,t)\) and subtract the term at zero.

\subsection{Filling all dimensions}

Here and below a bound on the number of coordinates permits appending
zeros. This simple observation lets us separate the analytic problem
of finding rows from the arithmetic of the available dimensions.

\begin{lemma}[Counting]\label{lem:count}
Fix positive integers \(A,C\) and an integer \(B\ge2\). Suppose
that for every sufficiently large integer \(r\), with \(h=B^r\), there is an
integer \(1\le N_h\le 2^{Ah}\) with the following property. For every
integer \(j\ge0\) there are at least \(4^jN_h h/C\) equilateral points in
dimension \(4^jN_h\). Then \(e_p(n)\ge c n\log n\) for all sufficiently
large \(n\), with \(c>0\) depending only on \(A,B,C\).
\end{lemma}
\begin{proof}
Take the largest \(h=B^r\) with \(Ah\le\lfloor\log_2 n\rfloor\).
For large \(n\) this is admissible, and
\(\lfloor\log_2 n\rfloor+1\le ABh\).
Now take the largest \(j\ge0\) with \(4^jN_h\le n\), possible since
\(N_h\le2^{Ah}\le n\). We have \(4^jN_h>n/4\).
After padding we have more than
\(n(\lfloor\log_2 n\rfloor+1)/(4ABC)\ge n\log n/(4ABC)\) points.
\end{proof}

The number \(j\) will count the extra bits allowed in \(\K\) after
the minimum in \cref{lem:field} is reached. Each extra bit quadruples
the dimension budget. The remaining work is to get \(h\) markers with
an initial budget of only \(O_p(h)\) bits.

\section{The row problem below two}\label{sec:profile}

Assume \(1\le p<2\) until the end of \cref{sec:lowcount}. The main
difficulty is a constraint on the coefficients of signed measures.
In a real coordinate one can put a scalar \(x\). The corresponding
contribution to a row is \(D_x\) with a prescribed sign. We cannot
simply multiply \(D_x\) by a convenient real number. We will obtain
integer multiplicities from character sums. By \cref{eq:hom}, a
common gain \(g\) on every row in a channel has the same effect on
its pairings as dilating every atom location by \(g^{2/p}\).
To see exactly which operations are allowed, it helps to state the
intermediate problem in full.

\subsection{A precise target for the rows}

For a binary space \(E\), let \(Z=\tagsp(E)=E\oplus E^*\) and set
\[
 q_E(t)=t_2(t_1),\qquad
 [\beta,t]=\beta_2(t_1)+t_2(\beta_1),\qquad
 \e(b)=(-1)^b\quad(b\in\F).
\]
The polar form \([\ ,\ ]\) identifies \(Z\) with its dual. The word
\(\beta\in Z\) will be called a \emph{tag}. We use two ways of
reading a scalar table \(P\colon Z\to\R\),
\begin{equation}\label{eq:reads}
 \rd_0(P,\beta)=\sum_{t\in Z}\e(q_E(t)+[\beta,t])D_{P(t)},
 \qquad
 \rd_1(P,\beta)=D_{P(\beta)} .
\end{equation}
The first is an unnormalized signed sum and the second a lookup.
Translating \(t\) by \(\beta\) gives
\(\sum_t\e(q_E(t)+[\beta,t])=|E|\e(q_E(\beta))\).
We will use this identity for several choices of \(E\).

A \emph{profile} consists of a binary stage space \(I\) of size \(h\),
a tag space \(Z\) as above, a finite set \(\pairs\) of indices for
pairs of bits, and a finite set of channels. Each stage \(i\in I\)
has a set \(S_i\subseteq\pairs\). A channel \(c\) specifies
\[
 Z_c\subseteq\pairs,\qquad d_c\in I^*,\qquad
 g_c>0,\qquad \ell_c\in\{0,1\},\qquad P_{c,i}\colon Z\to\R
 \quad(i\in I).
\]
Here \(Z_c\) is a mask, unrelated to the linear structure of \(Z\).
The row in channel \(c\) at stage \(i\) is
\begin{equation}\label{eq:profile}
 v_{i,c}(\beta)=
   \e(d_c(i))\,g_c\,2^{|S_i\triangle Z_c|}
              \rd_{\ell_c}(P_{c,i},\beta).
\end{equation}
Why this exponent? One free pair of bits with the sign \((-1)^{uv}\)
gives a factor of two, up to sign, by \cref{eq:linear-sum}. The
symmetric difference ensures that this sign splits into a stage sign
and a channel sign. This will be needed when the stages are added.

\begin{proposition}[Subquadratic profiles]\label{prop:profile}
There exist a power of two \(B\ge2\) and an integer \(M\ge1\),
depending only on \(p\), with the following property. For every integer \(J\ge1\) and
\(h=B^J\) there is a profile with
\begin{align}
 \sum_c Q_p(v_{i,c}(\beta),v_{k,c}(\beta))
   &=6\ind{i=k}\quad(\beta\in Z,\ i,k\in I),\label{eq:target}\\
 |\pairs|&\le Mh,\qquad (\bits E)^2\le Mh .\label{eq:profilecost}
\end{align}
Each channel admits a binary linear map \(\pi_c\colon Z\to U_c\)
injective on \(\{\beta:\exists i,\ v_{i,c}(\beta)\ne0\}\), with
\begin{equation}\label{eq:tagcost}
                 \sum_c |U_c|\le M|Z|.
\end{equation}
\end{proposition}

The proof occupies \cref{sec:scales,sec:mainrows,sec:repairs}.
We explain the idea first. At every tag the main signed sum will
give a row close, in energy, to one atom at a stage-dependent radius.
For \(i>k\), cancellation at the larger radius makes its interaction
with the older row \(k\) small. Four atoms at the older radius can
then change the sign of that interaction. We call this adjustable
four-atom measure a \emph{contact}. A character sum selects the
appropriate contact for a prescribed initial segment of the tag.

An exceptional tag can corrupt this selection. The remedy is to give
each failed test its own lookup channels. On the set where that test
fails one word can be reconstructed, which pays for the extra channels
in \cref{eq:tagcost}. We must also arrange that these repairs leave
enough freedom to make every diagonal exactly six. This is why we
work with signs on faces of a single box throughout.

\subsection{Two estimates for the distance kernel}

At \(p=1\) the geometry is particularly simple. Let \(I_x\) be the
interval joining \(0\) and \(x\). By \cref{eq:anchor},
\(Q_1(D_x,D_y)=2|I_x\cap I_y|\), where the bars denote length.
The pairing is twice the inner product of the interval indicators,
and \(|x-y|\) is the length of the symmetric difference of the intervals.

For all \(0<p<2\), \(Q_p\) is positive semidefinite on mass-zero
measures. Indeed
\[
 \mathfrak{c}_p=\int_0^\infty (1-\cos t)t^{-1-p}\,\dd t
\]
is finite and positive. Near zero use \(1-\cos t\le t^2/2\), and
near infinity use \(1-\cos t\le2\). A change of variables gives the
integral for \(\mathfrak{c}_p|x-y|^p\) with \(t\) replaced by \(t(x-y)\) in the
cosine. For \(\mu=\sum_x c_x\delta_x\) of mass zero we get
\begin{equation}\label{eq:negative}
 \mathfrak{c}_p Q_p(\mu,\mu)=
 \int_0^\infty\left|\sum_x c_x\exp(\mathrm i tx)\right|^2
                    t^{-1-p}\,\dd t\ge0 .
\end{equation}
Here the finite combination of absolutely integrable differences is
formed before separating the cosine terms. In particular,
Cauchy--Schwarz and \cref{eq:anchor} give
\begin{equation}\label{eq:weight}
 \begin{gathered}
 \wt(\mu)=\sum_{y\ne0}|c_y|\,|y|^{p/2},
   \qquad \mu=\sum_{y\ne0} c_y D_y ,\\
 |Q_p(\mu,\nu)|\le2\wt(\mu)\wt(\nu).
 \end{gathered}
\end{equation}
For an upper bound on the weight one can always count repeated
locations separately.

Call a mass-zero measure \(\mu=\sum_{y\ne0}c_y D_y\) \emph{neutral}
if
\begin{equation}\label{eq:neutral}
 \sum_{y\ne0}c_y=0,\qquad
 \sum_{y\ne0}c_y\sgn(y)|y|^{p-1}=0 .
\end{equation}
The first condition concerns mass \emph{off} the origin. At \(p=1\)
the two conditions say that the coefficients sum to zero on each
open half-line.

\begin{lemma}\label{lem:est}
There is \(C=C_p\ge1\) with both of the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose \(\mu\) is neutral, all its nonzero locations have
absolute value at least \(\rho a\), with \(a>0\), \(\rho\ge2\), and
\(\nu\) has mass zero with all locations in \([-a,a]\). Then
\begin{equation}\label{eq:remote}
 |Q_p(\mu,\nu)|\le C\rho^{p-2} a^{p/2}
             \left(\sum_{y\ne0}|c_y|\right)\wt(\nu).
\end{equation}
\item For \(g>0\) and \(r,s\ge0\) put
\begin{equation}\label{eq:fast}
 F_g(r,s)=g^{-1}Q_p(D_r,D_{g^{2/p}s}).
\end{equation}
For \(g\ge16\), on the square \([1,4]^2\), both
\(\sup|F_g|\) and its Lipschitz constant in the sum metric are at
most \(C g^{1-2/p}\).
\end{enumerate}
\end{lemma}

\begin{proof}
For \(|u|\le a,\ |y|\ge\rho a\), Taylor's theorem on
\([1/2,3/2]\) gives
\[
 Q_p(D_u,D_y)=|u|^p+pu\sgn(y)|y|^{p-1}
                  +O_p(|u|^2|y|^{p-2}).
\]
The first two terms cancel by \cref{eq:neutral}. The remainder is at
most \(C\rho^{p-2}a^{p/2}|u|^{p/2}\), giving (i). For (ii) put
\(z=g^{-2/p}\). We have
\[
 F_g(r,s)=g^{-1}r^p+g\bigl(s^p-(s-zr)^p\bigr).
\]
The two arguments in parentheses belong to \([1/2,4]\), where
\(x^p\) has bounded first and second derivatives. The difference
and both its first partial derivatives are \(O_p(z)\). Finally
\(g^{-1}\le g^{1-2/p}\) since \(p\ge1\). At \(p=1\) the remainder in (i) vanishes identically.
\end{proof}

\section{Scales, digits and scalar tables}\label{sec:scales}

For the proof of \cref{prop:profile}, we order the stages by their
base-\(B\) expansions. At level \(j\) we will treat all pairs whose
highest differing digit is \(j\). Two costs constrain the choice of
scales. A new letter of the tag has to encode the entire prefix of
earlier letters. At the same time the square of the total tag length
must be \(O_p(h)\). We meet both constraints by growing the successive
letter lengths like \(A^j\) and the corresponding blocks of stages
like \(A^{2j}\).

\subsection{A uniform choice of parameters}

Fix \(C\) from \cref{lem:est} and put
\begin{equation}\label{eq:eps}
 d_*=4-2^p,\qquad
 \delta=(d_*/8)^{2/p},\qquad
 \eps=\frac{d_*}{4\cdot10^6}.
\end{equation}
In particular \(0<\delta\le1\), \(0<\eps\le10^{-6}\).
Fix an odd positive integer \(F\) with \(F(2/p-1)\ge6\).
This exponent will be used in the lookup channels.

First choose integers \(L,V\) such that for all integers \(r\ge8\)
we can take a nonnegative integer \(m\) and \(R\in(0,1]\) satisfying
\begin{equation}\label{eq:reset}
 (m+1)r^4<r^L,\qquad
 (2m+1)R^{p-1}=1,\qquad
 r^{-V}\le R,\qquad R^{p/2}\le r^{-L-4}.
\end{equation}
At \(p=1\), take \(L=6,V=20,m=0,R=r^{-20}\). For \(1<p<2\)
choose a positive integer \(U\) with
\(Up/(2(p-1))\ge U+10\), possible since \(p<2\).
Take \(L=U+6,\ V\ge(U+1)/(p-1)\), \(m=r^U\) and
\(R=(2m+1)^{-1/(p-1)}\). The inequalities follow from
\(r^U\le2m+1\le r^{U+1}\).

Choose a power of two \(A>2(L+1)\), write \(B=A^2=2^b\), and fix
positive integers \(G,N\) with
\begin{equation}\label{eq:parameters}
 \begin{gathered}
 G\ge L+6,\qquad G\ge2V+1,\qquad G(2-p)\ge L+3,\\
 N=K_0+10b,\qquad
 2^{K_0}\ge\max\{128C,\delta^{-1},\eps^{-2}\}.
 \end{gathered}
\end{equation}
These choices finish the part that depends on \(p\) alone.

Fix \(J\ge1\). The stage space \(I=(\F^b)^J\) has size \(h=B^J\).
Identify each digit with an integer in \(\{0,\ldots,B-1\}\) by binary
expansion. Write \(i=(i_0,\ldots,i_{J-1})\), least significant digit
first. For \(i\ne k\) let \(j(i,k)\) be the largest position at which
the digits differ. At each position \(0\le j<J\) define
\begin{equation}\label{eq:levels}
 \begin{aligned}
 t_j&=NA^j,& r_j&=2^{t_j},& q_j&=r_j^L,\\
 d_j&=GN(2B^j-A^j),& g_j&=Gt_j,& \sigma_j&=2^{2g_j},\\
 b_j&=B^{j+1},& \xi_j&=b_j^{-1},& \tau_j&=r_j^{-1}.
 \end{aligned}
\end{equation}
Use \cref{eq:reset} at \(r=r_j\) to obtain \(m_j,R_j\). The stage
exponents, gains and radii are
\begin{equation}\label{eq:gains}
 n_i=\sum_j d_j i_j,\qquad H_i=2^{2n_i},\qquad a_i=H_i^{2/p}.
\end{equation}
Thus \(H_i=a_i^{p/2}\) is precisely the weight of \(D_{a_i}\).

\begin{lemma}[Scale bounds]\label{lem:scale}
For \(i>k\), \(j=j(i,k)\), we have \(H_i/H_k\ge\sigma_j\)
and \(a_i/a_k\ge\sigma_j\). With
\(H_{i,>v}=2^{2\sum_{\ell>v}d_\ell i_\ell}\) we also have
\begin{equation}\label{eq:truncated}
  H_{i,>v}/H_{k,>v}\ge(H_i/H_k)^{1/2}\qquad(v<j).
\end{equation}
Set
\[
 N_j=\prod_{\ell<j}(q_\ell r_\ell)^2,\qquad
 \rho_j=\delta\sigma_j\prod_{\ell\le j} R_\ell .
\]
At every level we have
\begin{align}
 &b_j,N_j\le r_j,\qquad \tau_j\le\eps^2\xi_j^{10},\qquad
 2^{g_j}\ge16,\qquad \rho_j\ge2,\label{eq:scale1}\\
 &128q_jr_j^2 R_j^{p/2}\le\tau_j,\qquad
 \frac{128Cq_jr_j^4}{\sigma_j}\le\tau_j,\qquad
 128Cq_jr_j\rho_j^{p-2}\le\tau_j.\label{eq:scale2}
\end{align}
Finally
\begin{equation}\label{eq:bitbound}
 \left(\sum_j(L+1)t_j\right)^2\le N^2 h,\qquad
 \sum_j (B-1)d_j\le 2GNh .
\end{equation}
\end{lemma}
\begin{proof}
We have \(d_0=g_0\) and \(d_{j+1}\ge Bd_j+g_{j+1}\) since
\(B\ge2A\). Induction gives
\(d_j\ge g_j+\sum_{\ell<j}(B-1)d_\ell\).
The digit at \(j\) therefore guarantees \(n_i-n_k\ge g_j\),
whatever the lower digits. This proves the first assertions since
\(2/p\ge1\). Swapping the digits through \(v<j\) between \(i,k\)
preserves their order. Writing \(n_i-n_k\) as the difference of
the high parts plus the difference of the low parts, the swap
negates just the latter. Hence the high difference is at least
half the total, proving \cref{eq:truncated}.

For the remaining inequalities note that
\(2(L+1)\sum_{\ell<j}t_\ell\le t_j\) and
\(t_j\ge K_0+10b(j+1)\). These give \(N_j\le r_j\) and the
first three bounds in \cref{eq:scale1}. Also
\(\sum_{\ell\le j}t_\ell\le2t_j\) and \(\delta\ge r_j^{-1}\),
so \(\rho_j\ge r_j^{2G-2V-1}\ge r_j^G\).
By \cref{eq:reset,eq:parameters} the three expressions on the left
in \cref{eq:scale2} are at most
\[
 128r_j^{-2},\qquad
 128C r_j^{L+4-2G},\qquad 128C r_j^{L+1-G(2-p)} .
\]
Each is at most \(r_j^{-1}\). Summing the geometric progressions
in \cref{eq:levels} gives \cref{eq:bitbound}, using \(A^{2J}=h\).
\end{proof}

We will repeatedly use two summability bounds. For any fixed \(i\)
there are at most \(b_j\) other stages at level \(j\), so
\begin{equation}\label{eq:sumxi}
 \sum_{k\ne i}\xi_{j(i,k)}^2\le\sum_j \xi_j\le1,\qquad
 \sum_{j\ge v}\tau_j\le\eps^2\xi_v^9 .
\end{equation}
The second follows by taking out \(\xi_v^9\) and summing the remaining
\(\xi_j\).

\subsection{A letter that writes differences of atoms}\label{sec:letter}

A letter of the tag at level \(j\) belongs to
\(\mathbb F_{q_j}^2\times\mathbb F_{r_j}^2\). For the moment suppress
the subscript \(j\). On a field plane use the weight
\[
 w_{(a,b)}(u,v)=\e\bigl(\Tr(uv+bu+av)\bigr).
\]
Thus we store a dual word as \((a,b)\) with \(b\) multiplying the
first physical coordinate. The weight of a letter is the product of
the weights on its two planes. On a punctured line \((u,su)\)
of the first plane the sum is \(q\ind{b+sa+\sqrt{s}=0}-1\)
by \cref{eq:line}. Call the indicated equality a \emph{hit}.
For a fixed \((a,b)\) at most two slopes hit, since each satisfies
\(a^2s^2+s+b^2=0\).

Reserve \(r^3\) slots of multiplicity one and \(r^3\) slots of
multiplicity \(m\). Give each slot as many private first-plane
slopes as its multiplicity. This is possible with a slope to spare
by \cref{eq:reset}. A slot of multiplicity zero is allowed. To write a
pair of real numbers \((x,y)\) in one slot, use its punctured lines
in the first plane. Above a point on these lines put \(x\) at the
origin of the second plane, and \(y\) at the nonzero points on its
horizontal axis. Put zero at all unused locations. Different slots
never use the same location. In particular the zero letter remains
available for a previous value.

For a frequency letter \(((a,b),(a',b'))\), the contribution of
a slot of multiplicity \(d\) to the signed sum is
\begin{equation}\label{eq:slot}
 \alpha(D_x+\lambda D_y),\quad
 \alpha=q\,\#\{\text{hits in the slot}\}-d,\qquad
 \lambda=r\ind{b'=0}-1 .
\end{equation}
In particular \(|\alpha|\le3q,\ |\lambda|\le r\).
The letter \emph{passes} if no reserved slope hits and \(b'\ne0\).
In that case \cref{eq:slot} equals \(d(D_y-D_x)\).
To reverse its sign at passing letters we interchange \(x,y\).
We make no such sign assertion about a letter that fails. There
exists a passing letter, for one can take \((a,b)=(0,\sqrt{s_0})\)
with \(s_0\) unused and \(b'=1\).

Let \(E=\prod_j(\mathbb F_{q_j}\oplus\mathbb F_{r_j})\), so the whole
word space is \(Z=\tagsp(E)\) by the trace identification. We have
\((\bits E)^2\le N^2 h\). For each failing letter, choose once and
for all one test it fails, called its \emph{name}. A named class may
be a proper subset of the hit set. In a class with a named first-plane
slope \(s\) we can discard the word \(b\) and recover it as
\(sa+\sqrt s\). In the other class we can discard \(b'=0\).
These operations define linear projections \(\pi_{j,e}\) of the entire
word, indexed by the failure name \(e\) at level \(j\). Their output
spaces satisfy
\begin{equation}\label{eq:failcost}
 \sum_e |\im\pi_{j,e}|
 \le |Z|\left(\frac{(m_j+1)r_j^3}{q_j}+\frac1{r_j}\right)
 \le 2|Z|/r_j .
\end{equation}
Each projection is injective on its named class. We will charge only
for these output spaces when adding channels on failed tests.

\subsection{Prefixes and histories}\label{sec:history}

Write \(W_\beta(t)=\e(q_E(t)+[\beta,t])\), the product of the
letter weights. Choose a fixed passing filler in each frequency
letter. Denote by \(C_j\beta\) the first \(j\) letters of \(\beta\)
followed by the fixed fillers. Let \(L_j\beta\) retain the prefix
through the last failure before \(j\), padding the rest with fillers.
If there was no such failure, \(L_j\beta=C_0\beta\). We call
\(L_j\beta\) the history. A history may contain passing letters
before a failure. It is only the final run of passing letters that
we erase. Prefix lengths range from 0 to \(J\), with \(C_J=\id\).
We have \(C_m C_n=C_m\) for \(m\le n\), and
\(C_j L_j=L_j=L_j L_j\).

Use \(\mathcal P_j\) for physical words zero from position \(j\)
onwards. There are \(N_j\) such words, using the same product definition at
\(j=J\), and also \(N_j\) possible
frequency prefixes of length \(j\). Orthogonality gives
\begin{equation}\label{eq:prefix}
 \sum_{t\in\mathcal P_j} W_\beta(t)W_\eta(t)
                 =N_j\ind{C_j\beta=C_j\eta}.
\end{equation}
The quadratic signs cancel, leaving an ordinary character on the
prefix. This identity will turn many simultaneous scalar assignments
into just one prescribed term at a passing letter.

\section{Cancelling pairings between stages}\label{sec:mainrows}

We build the main channel of the profile. In this channel the row
at stage \(i\) will be \(H_i^{-1}M_i(\beta)\) with
\(M_i=\rd_0(f_i,\cdot)\). Its table \(f_i\) is built by extending
prefixes one letter at a time. Start with \(f_i(0)=a_i\). Write
\[
 M_i^j(\beta)=\sum_{t\in\mathcal P_j} W_\beta(t)D_{f_i(t)},
 \qquad M_i^0=D_{a_i},\qquad M_i=M_i^J.
\]
To extend a prefix of length \(j\), retain its previous value at the
zero letter and use the slots of \cref{sec:letter} at all other
letters. A slot specifies a fixed set of slopes for the new letter.
It can be reused at different physical prefixes because these specify
disjoint sets of entries. We assign a separate slot to each moment
correction and reuse the same two slots at every prefix for a given
pairing correction.

\subsection{Cancelling two moments at once}

Consider the operator
\[
 K_j=m_j\dil_{-R_j}-(m_j+1)\dil_{R_j}.
\]
On the two quantities in \cref{eq:neutral} it acts by the respective
multipliers \(-1\) and \(-(2m_j+1)R_j^{p-1}=-1\). Thus
\(\mu+K_j\mu\) is neutral for every anchored \(\mu\).
A difficulty with repeating this operation is that we would also be
contracting the contacts intended for older stages. To prevent this
we apply \(K_j\) only to the difference from a reference row,
\[
 U_i^0=0,\qquad U_i^j(\beta)=M_i^j(C_{j-1}\beta)\quad(j\ge1).
\]
At a passing letter we want the row before adding new contacts to be
\begin{equation}\label{eq:resetrow}
 P_i^j=M_i^j+K_j(M_i^j-U_i^j).
\end{equation}

Here is a scalar implementation. For every \(t\in\mathcal P_j\)
with \(y=f_i(t)\), place the ordered pairs
\[
 (R_jy,-R_jy)\ \text{with multiplicity }m_j,\qquad
 (R_jy,0)\ \text{with multiplicity }1
\]
at prefix \(t\). Their contribution at a passing letter, before
multiplication by \(W_\beta(t)\), is \(K_jD_y\).
For \(j>0\) place additional copies at the prefix obtained from \(t\)
by setting its last letter to zero. Orient each copy by the negative
of the weight of the erased physical letter at the fixed passing
filler. In other words, keep the indicated order for sign \(+1\)
and reverse it for sign \(-1\). The prefix weight times this sign
is \(-W_{C_{j-1}\beta}(t)\), by the product formula for \(W\).
Summing gives exactly \cref{eq:resetrow}. We assign separate slots
even to copies placed at the same prefix.

\subsection{Selecting a contact by its prefix}

For \(a>0\) and \(x\in[-1,1]\) let
\begin{equation}\label{eq:contact}
 \begin{aligned}
 u(x)&=\delta+(1-\delta)(1+x)/2,\\
 V(a,x)&=D_{au(x)}+D_{-au(x)}-D_{au(-x)}-D_{-au(-x)}.
 \end{aligned}
\end{equation}
This measure is neutral and odd in \(x\). It has weight at most
\(4a^{p/2}\), with every nonzero location of absolute value in
\([\delta a,a]\). Its pairing with a single atom changes sign
by a definite amount. In fact \cref{eq:anchor,eq:weight,eq:eps} give
\begin{equation}\label{eq:contact-end}
 Q_p(V(1,1),D_1)\ge4-2^p-4\delta^{p/2}
     =d_*/2\ge1000\eps .
\end{equation}

For every \(i>k\) at level \(j=j(i,k)\) introduce one real parameter
\(x_{ik,\lambda}\in[-1,1]\) for each possible history
\(\lambda=L_j\beta\). For every one of the \(N_j\) padded frequency
prefixes \(\eta=C_j\eta\), use two slots of multiplicity one. At
every physical prefix \(t\in\mathcal P_j\), set
\(x=x_{ik,L_j\eta}\) and write in those slots the two pairs
\[
     (a_k u(-x),a_k u(x)),\qquad (-a_k u(-x),-a_k u(x)),
\]
both oriented by \(W_\eta(t)\). By \cref{eq:prefix}, only the
prefix \(\eta=C_j\beta\) survives at a passing letter. The total
number of slots needed at this stage and level, including the
previous moment adjustments, is at most
\((4+2b_j)N_j\le r_j^3\), by \cref{eq:scale1} and \(r_j\ge8\).
Thus there is room for each multiplicity separately. All assignments
are continuous functions of the parameters, even when two atom
locations coincide.

Combining the two operations, whenever letter \(j\) passes we get
\begin{equation}\label{eq:advance}
 M_i^{j+1}(\beta)=P_i^j(\beta)+
        N_j\sum_{\substack{k<i\\j(i,k)=j}}V(a_k,x_{ik,L_j\beta}) .
\end{equation}
Inductively, every output of a passing letter is neutral. Indeed the
reference is either zero or the output at a passing filler. For
\emph{every} prefix we have
\(P_i^j=U_i^j+(\id+K_j)(M_i^j-U_i^j)\).
The first term is neutral by induction and the second by the two
multipliers of \(K_j\). Each added contact is neutral as well.

\begin{lemma}[Passing letters]\label{lem:passing}
If letter \(v\) passes, then
\(M_i(C_{v+1}\beta)=M_i(C_v\beta)\). In particular
\(M_i(C_j\beta)=M_i(L_j\beta)\).
If \(j<J\) and all letters from \(j\) onwards pass, then
\begin{equation}\label{eq:suffix}
 M_i(\beta)=P_i^j(\beta)+
 \sum_{\substack{k<i\\l=j(i,k)\ge j}}
          N_l V(a_k,x_{ik,L_l\beta}).
\end{equation}
\end{lemma}
\begin{proof}
The right side of \cref{eq:advance} depends only on the prefix
before the passing letter. Replacing that letter by its filler
therefore leaves this output unchanged. In particular, if the next
letter also passes, its adjustment \(K_{j+1}(M_i^{j+1}-U_i^{j+1})\)
vanishes. Iteration gives \cref{eq:suffix}. For a word padded after
a passing \(v\), all later histories omit that letter, so the same
formula gives the first assertion. Erasing the final run of passing
letters one at a time gives the second.
\end{proof}

\subsection{Estimates valid even when tests fail}

All the following bounds hold throughout the parameter box. The
importance of this uniformity is that the other contacts may be
moving at the same time as the one whose pairing we are estimating.

\begin{lemma}\label{lem:tails}
Every entry of \(f_i\) has absolute value at most \(a_i\). We have
\begin{align}
 \wt(M_i-D_{a_i})&\le 2\eps^2H_i,\label{eq:tail}\\
 \wt(M_i(C_{v+1}\beta)-M_i(C_v\beta))
       &\le4\eps^2\xi_v^9 H_i .\label{eq:step}
\end{align}
Consequently, writing \(m_{ik}(\beta)=Q_p(M_i,M_k)/(H_iH_k)\)
and \(\Delta_v f(\beta)=f(C_{v+1}\beta)-f(C_v\beta)\), we have
\begin{equation}\label{eq:mainbounds}
 0\le m_{ii}\le3,\qquad |\Delta_v m_{ik}|\le64\eps^2\xi_v^9 .
\end{equation}
\end{lemma}
\begin{proof}
The radius bound follows by induction. The old entries are contracted
by \(R_j\le1\) or retained, and all new contacts have smaller
radii. At any frequency a slot with both radii at most \(a\) costs
at most \(6q_jr_j a^{p/2}\) in weight, by \cref{eq:slot}.
At most \(4N_j\) slots for the moment adjustments are used at one
prefix each, and their radii are at most \(R_j a_i\). Thus their
total weight is at most
\(24q_jr_j N_j R_j^{p/2}H_i\le\tau_jH_i\).
The \(2b_jN_j\) possible contact slots are used at \(N_j\)
prefixes each, with \((p/2)\)-powers of radii at most
\(H_i/\sigma_j\). Their weight is at most
\[
 12q_jr_j b_j N_j^2 H_i/\sigma_j\le\tau_j H_i .
\]
Both estimates use \cref{eq:scale1,eq:scale2}. Summing the two
costs over \(j\) proves \cref{eq:tail}. The two terms in
\cref{eq:step} agree up to prefix length \(v\), so their difference
costs at most \(4H_i\sum_{j\ge v}\tau_j\).
Use \cref{eq:sumxi}. In particular \(\wt(M_i)\le1.1H_i\).
Nonnegativity follows from \cref{eq:negative} and the upper bounds
follow by applying \cref{eq:weight} to the diagonal and to the two
terms obtained by differencing a bilinear pairing.
\end{proof}

\subsection{Control on the two faces}

\begin{lemma}\label{lem:mainface}
Let \(i>k\), \(j=j(i,k)\), and \(s\in\{-1,1\}\). On the face
\(x_{ik,L_j\beta}=s\) we have
\begin{equation}\label{eq:mainface}
 s\,\frac{H_i}{H_k}\,m_{ik}(C_j\beta)\ge200\eps .
\end{equation}
\end{lemma}
\begin{proof}
Work throughout at \(C_j\beta\). All letters from \(j\) onwards pass,
so \cref{eq:suffix} applies. We estimate the pairing of each term
there with \(M_k\), in units of \(H_k^2\).

\emph{The part inherited from earlier levels.}
Every nonzero value in a prefix of length \(n\) has absolute value
at least
\[
      \delta\left(\prod_{\ell<n} R_\ell\right)a_d
\]
for some \(d=i\) or some \(d<i\) with \(j(i,d)<n\).
This follows inductively. A new contact at level \(\ell\) originates
at a radius at least \(\delta a_d\) with \(j(i,d)=\ell\), and
each subsequent extension can shrink a nonzero radius by at most its
specified factor \(R_\ell\). At length \(j\), each such \(d\)
agrees with \(i\) from position \(j\) upwards, hence
\(a_d\ge\sigma_j a_k\). Including the extra factor \(R_j\) in
\cref{eq:resetrow}, the nonzero locations of \(P_i^j\) have absolute
value at least \(\rho_j a_k\). This row is neutral. Its sum of
absolute coefficients off zero is at most
\((1+2(2m_j+1))N_j\le5q_jr_j\). By \cref{eq:remote,eq:scale2},
using \(\wt(M_k)\le2H_k\), we obtain
\[
             |Q_p(P_i^j,M_k)|\le \tau_j H_k^2.
\]

\emph{The other contacts.}
Take \(d\ne k\) in the sum in \cref{eq:suffix} and put
\(l=j(i,d)\ge j,\ t=j(k,d)\). If \(d>k\), its nonzero
contact locations have absolute value at least
\(\delta a_d\ge\rho_t a_k\). By neutrality and \cref{eq:remote}
the pairing before multiplication by \(N_l\) is at most
\(8C\rho_t^{p-2}H_k^2\) in absolute value. If \(d<k\),
\cref{eq:weight} gives \(16H_dH_k\le16H_k^2/\sigma_t\).
In both cases multiplication by \(r_t\) still gives at most
\(\tau_t H_k^2\), by \cref{eq:scale2}. Now \(N_l\le N_j r_t\).
Indeed either \(l=j\) or \(l>j\), in which case \(t=l\)
and \(N_l\le r_l\). The sum of these errors is therefore bounded by
\[
 N_j H_k^2\sum_t b_t\tau_t\le N_j\eps^2 H_k^2
\]
using \cref{eq:scale1,eq:sumxi}.

\emph{The selected contact.}
By oddness, homogeneity and \cref{eq:contact-end}, its signed pairing
with \(D_{a_k}\) is at least \(1000\eps H_k^2\) before the factor
\(N_j\). Replacing \(D_{a_k}\) by \(M_k\) costs at most
\(16\eps^2 H_k^2\) by \cref{eq:weight,eq:tail}. This leaves at least
\(900\eps N_j H_k^2\) after multiplication. Subtracting both previous
errors, using \(N_j\ge1\), proves \cref{eq:mainface}.
\end{proof}

\section{Repairs at failed tests}\label{sec:repairs}

The estimate in \cref{lem:mainface} concerns \(C_j\beta\). To
reach \(\beta\) we must restore the letters at \(v=j,\ldots,J-1\).
A passing letter makes no change by \cref{lem:passing}. At a failure
we need to change one mixed pairing by a controlled amount without
paying for one channel per pair of stages. We reuse a channel for
the same pair of low digits in every high-digit block. Its scale
will be constant inside such a block and will change rapidly between
blocks.

\subsection{The three gains}

First we verify that the gains needed in this argument fit
\cref{eq:profile}. Put \(U_j=(B-1)d_j,\ u_{ij}=i_jd_j\).
Index ordinary pairs of bits by
\[
 \pairs=\{(j,a,l,e):0\le j<J,\ 1\le a\le U_j,\
                         1\le l\le F,\ e\in\{0,1\}\}.
\]
Choose \(A_{ij}\subseteq\{1,\ldots,U_j\}\) of size \(u_{ij}\) and
\(B_0\subseteq\{1,\ldots,F\}\) of size \((F-1)/2\).
Include a pair in \(S_i\) when the two statements \(a\in A_{ij}\)
and \(l\in B_0\) agree. Use the empty mask in the main channel.
The mask \(Z_*\) consists of all pairs with \(l\in B_0\).
For a mask \(Z_v\), use the same rule for \(j>v\), and take exactly
the pairs with \(e=1\) for \(j\le v\). Counting gives
\begin{equation}\label{eq:masks}
 \begin{aligned}
 |S_i|&=\sum_j(F+1)U_j-2n_i,\\
 |S_i\triangle Z_*|&=\sum_j2FU_j-2Fn_i,\\
 |S_i\triangle Z_v|&=\sum_{j\le v}FU_j+\sum_{j>v}2FU_j
                              -2F\sum_{j>v}u_{ij}.
 \end{aligned}
\end{equation}
For example, for fixed \(j,a\) the number of pairs in \(S_i\)
is \(F-1\) or \(F+1\) according as \(a\in A_{ij}\) or not. Flipping
membership whenever \(l\in B_0\) makes the count zero or \(2F\),
respectively. Flipping it for \(e=1\) makes the count \(F\) in
either case.

In each line absorb the term independent of \(i\) by choosing \(g_c\)
to be two to the negative of that term. The three resulting
prefactors in \cref{eq:profile}, apart from the sign, are
\[
 H_i^{-1}\quad\text{(main)},\qquad
 (H_i^F)^{-1}\quad\text{(all tags)},\qquad
 (H_{i,>v}^F)^{-1}\quad\text{(failure at level \(v\))}.
\]
The main channel uses \(d_c=0,\ell_c=0,P_{c,i}=f_i\).
All further channels use \(\ell_c=1\).

For a lookup with prefactor \(G_i^{-1}\), sign \(\alpha_i=\e(d_c(i))\),
weight \(w\ge0\) and radius \(r_i\), put the scalar
\(w^{1/p}G_i^{2/p}r_i\) at the tag in question. By homogeneity the
pairing in this channel between \(i\) and \(k\) is
\begin{equation}\label{eq:pulse}
 w\alpha_i\alpha_k F_{G_i/G_k}(r_k,r_i).
\end{equation}
The diagonal
is \(2w|r_i|^p\), independently of \(G_i\). A radius zero makes the
channel inactive at that stage.

For \(i>k\) write \(j=j(i,k)\), \(X=H_i/H_k\).
When \(G_i=H_i^F\), or when \(G_i=H_{i,>v}^F\) with \(v<j\),
the ratio \(g=G_i/G_k\) is at least \(X^{F/2}\) by
\cref{eq:truncated}. Thus \(g\ge16\), and
\begin{equation}\label{eq:speed}
       Cg^{1-2/p}X\le C X^{-2}\le C/\sigma_j
                             \le\tau_j .
\end{equation}
This is the reason for choosing \(F(2/p-1)\ge6\). By \cref{lem:est}
it controls both the interaction and its sensitivity to the two radii.

\subsection{Two signed lookups for each ordered pair}

The residue of a stage at level \(v\) consists of its digits through
\(v\), a word with \(b_v\) possible values. Two stages belong to the
same block if their digits strictly above \(v\) agree. Write
\(i[s]\) for the stage obtained by replacing the residue of \(i\)
by \(s\). For unequal residues \(r,s\) let \(j(r,s)\) be their
highest differing position. Put
\[
 E_v=\eps\xi_v^4,\qquad
 w_v(r,s)=E_v\,\xi_{j(r,s)}^2\quad(r\ne s),\qquad w_v(r,r)=0.
\]
By the same count as in \cref{eq:sumxi},
\(\sum_s w_v(r,s)\le E_v\) and \(\sum_v E_v\le\eps\).

For every level \(v\), failure name at \(v\), and ordered pair
\(r\ne s\), use two channels of weight \(w_v(r,s)\) and
\(G_i=H_{i,>v}^F\). They are active only at tags with this failure
name. The first has the constant sign \(+1\). In the second use a
binary character on the residue taking opposite signs at \(r,s\).
Take a bit where the residues differ and use its sign. This gives
a character of \(I\) because we use binary addition on the
\(b(v+1)\) retained bits.
Set the radii as follows.
\begin{itemize}
\item At a stage with residue \(s\) use radius 2 in both channels.
\item At a stage \(i\) with residue \(r\), put \(k=i[s]\). For \(i>k\)
use radii \(2+z\) and \(2-z\), respectively, with a new parameter
\(z=z_{ik,v,C_{v+1}\beta}\in[-1,1]\). For \(i<k\) use radius 2
in both channels.
\item All other radii are zero.
\end{itemize}
In particular the assignment at level \(v\) depends only on
\(C_{v+1}\beta\). The scalar at a lookup is free to depend on the
stage, even though the mask and character are shared.

Let \(S_{ik}(\beta)\) denote the pairing summed over all these
channels. In \(\Delta_v S_{ik}\) the earlier levels agree, and the
later ones are inactive on both padded words. What remains is exactly
the level \(v\) contribution if \(v\) fails, and zero if \(v\) passes.
We need three bounds on this sum.

\begin{lemma}\label{lem:sparse}
For all \(i\) we have
\[
 0\le S_{ii}\le128\eps,\qquad
          |\Delta_v S_{ii}|\le128E_v .
\]
If \(i>k\), \(j=j(i,k)\), \(X=H_i/H_k\), then
\begin{equation}\label{eq:sparse-small}
              X|S_{ik}(C_j\beta)|\le 2\eps .
\end{equation}
If \(v\ge j\) fails, then on the face
\(z_{ik,v,C_{v+1}\beta}=s_0\in\{-1,1\}\) we have
\begin{equation}\label{eq:sparse-large}
            s_0\,\Delta_v S_{ik}(\beta)\ge2 E_v\xi_j^2.
\end{equation}
\end{lemma}
\begin{proof}
For a fixed tag, stage and level, at most one failure name is active. The
sum of the incident weights is at most \(4E_v\), counting both
orders and both signs. Each diagonal is at most \(32\) times its
weight, by \cref{eq:pulse} and the radius bound \(4\). This proves
the first two estimates. At \(C_j\beta\) only levels \(v<j\) can
contribute. By \cref{eq:speed} the sum of the absolute values times
\(X\) is at most \(4\tau_j\sum_{v<j}E_v\le2\eps\).

For the last estimate \(i,k\) are in the same block, so their gains
are equal. Only the two orders of their residue pair can contribute.
The order starting at the earlier stage gives zero, since its equal
radii occur with opposite mixed signs. In the other order the sum is
\[
 E_v\xi_j^2\bigl(Q_p(D_2,D_{2+z})-Q_p(D_2,D_{2-z})\bigr)
       =E_v\xi_j^2\bigl((2+z)^p-(2-z)^p\bigr).
\]
At \(z=s_0\) the signed difference is \(3^p-1\ge2\).
\end{proof}

\subsection{Filling the diagonal and solving the equations}\label{sec:diagonal}

Use one more lookup with trivial character, weight one,
\(G_i=H_i^F\), and radius
\begin{equation}\label{eq:dense}
 r_i(\beta)=\left(\frac{6-m_{ii}(\beta)-S_{ii}(\beta)}{2}\right)^{1/p}.
\end{equation}
The base lies in \([1,3]\) by \cref{eq:mainbounds,lem:sparse},
so \(1\le r_i\le4\). Write \(D_{ik}^*(\beta)\) for this last
pairing. By \cref{eq:pulse}, \(m_{ii}+S_{ii}+D_{ii}^*=6\)
identically. The inverse power \(t^{1/p}\) is 1-Lipschitz on
\([1,\infty)\). Thus
\[
 |\Delta_v r_i|\le(64\eps^2\xi_v^9+128E_v)/2\le96E_v .
\]
For \(i>k\) and \(j,X\) as before, \cref{eq:speed,lem:est} give
\begin{equation}\label{eq:dense-small}
 X|D_{ik}^*|\le\tau_j\le\eps,\qquad
 |\Delta_v D_{ik}^*|\le192\tau_j E_v\le E_v\xi_j^2 .
\end{equation}
Both the radius and the pairing have zero increment at a passing
letter by \cref{lem:passing} and the definition of \(S_{ik}\).

\begin{proof}[Proof of \cref{prop:profile}]
Write \(\Psi_{ik}=m_{ik}+S_{ik}+D_{ik}^*\). The contact and lookup
variables together form a finite cube. All pairings are continuous
on this cube, since the choices of slots, failing tests and signs
are fixed independently of the variables. For each \(i>k\),
\(j=j(i,k)\), impose the following equations.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each history \(\lambda=L_j\lambda\), impose
\(\Psi_{ik}(\lambda)=0\) on the coordinate \(x_{ik,\lambda}\).
\item For each \(v\ge j\) and padded word \(\lambda=C_{v+1}\lambda\)
failing at \(v\), impose \(\Delta_v\Psi_{ik}(\lambda)=0\) on the
coordinate \(z_{ik,v,\lambda}\).
\end{enumerate}
Unused coordinates may have identically zero equations. In (i) the
signed main term on either face, multiplied by \(X\), is at least
\(200\eps\) by \cref{lem:mainface}. The other terms together cost
at most \(3\eps\) by \cref{eq:sparse-small,eq:dense-small}.
In (ii) the signed increment from the two kinds of lookup is at least
\(E_v\xi_j^2\ge\eps\xi_v^6\) by
\cref{eq:sparse-large,eq:dense-small}. This exceeds the possible
main error \(64\eps^2\xi_v^9\). Thus \cref{lem:box} gives a common
zero. For an arbitrary word \(\beta\), the pairing at \(C_j\beta\)
equals that at \(L_j\beta\), since passing increments vanish.
It is zero by (i). At a failed \(v\ge j\) use (ii) with
\(\lambda=C_{v+1}\beta\), for which \(C_v\lambda=C_v\beta\).
Telescoping from \(j\) to \(J-1\) now gives \(\Psi_{ik}(\beta)=0\).
Symmetry gives the other
order, and the diagonal has already been fixed.

It remains to count the resources. The main and final channels can
keep the whole tag. A channel on a named failure has support in its
named class, so uses the projection of \cref{eq:failcost}. Summing
over all pairs and signs at level \(v\) costs at most
\(4b_v^2|Z|/r_v\le4\xi_v|Z|\) by \cref{eq:scale1}. Thus the total
is at most \(6|Z|\). Also \(|\pairs|=2F\sum_j U_j\le4FGNh\)
and \((\bits E)^2\le N^2 h\). A fixed integer \(M\) dominating the
three constants proves \cref{eq:profilecost,eq:tagcost}.
\end{proof}

\section{Realizing the rows by scalar coordinates}\label{sec:chart}

A profile has a different table for each stage and two ways to read a
tag. We must now produce a \emph{single} ordinary table per channel,
with the normalized rows of \cref{eq:row}. The calculation has three
parts. A linear system exposes a word \(w\) in a character sum. A
second sum supplies the desired quadratic phase of that word. Finally
the phase factors over the pairs of bits, the stage and the tags.
We keep track of the signs in this calculation, since a sign depending
jointly on the channel and the stage could spoil orthogonality.

Fix a profile as in \cref{prop:profile}, allowing the common diagonal
to be \(T>0\). We have \(h\ge2\), so the order required below
is a power of two greater than one.
Let \(W\) be a binary field of order \(Q\), with a fixed binary linear
identification
\begin{equation}\label{eq:packing}
 W=(\F^2)^{\pairs}\oplus\tagsp(I)\oplus Z\oplus Z,\qquad
 Q=4^{|\pairs|}h^2|Z|^2 .
\end{equation}
Write \(x\in W\) as \((x_A,(x_M,x_N),x_T,x_Z)\) with
\(x_M\in I,\ x_N\in I^*\). Let \(\DD\) be a quadratic extension
of \(W\), with basis \(1,\theta\). We view \(W\) as a subfield of
\(\DD\) and identify a bit with its multiple of the field element 1.

\begin{proposition}[Local tables]\label{prop:chart}
Let \(h\ge2\) and let a profile satisfy \cref{eq:target}
with \(6\) replaced by \(T>0\).
There is a binary space \(R_0\), \(|R_0||Z|=|\DD|^{14}\), and
one scalar table per channel on the dual of
\[
 \freq=W^2\oplus R_0\oplus I^*\oplus Z,\qquad
 f=(\lambda,\rho,\sigma,\zeta),\qquad \lambda=(a,s).
\]
Write \(u(f)\) for the tuple of their normalized rows, and put
\(T_0=hT\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item If \(s\ne0\), then
\begin{equation}\label{eq:markerGram}
 Q_p(u(\lambda,\rho,\sigma,\zeta),u(\lambda,\rho,\sigma',\zeta))
       =T_0\ind{\sigma=\sigma'} .
\end{equation}
There is \(\beta=\beta(\lambda,\rho)\in Z\) such that
\(u_c(f)\ne0\) implies \(v_{i,c}(\zeta+\beta)\ne0\) for some \(i\).
\item If \(s=0\) and \(a\ne0\), then \(Q_p(u(f),u(f))\le4T_0\).
If \(\lambda=0\) and \(f\ne0\), then \(u(f)=0\).
\end{enumerate}
\end{proposition}

\subsection{A linear system with one exceptional line}

Extend \(1\in W\) to a binary basis and take the corresponding
coordinate functional \(\tau\), so \(\tau(1)=1\).
Choose a binary basis of \(\DD\) with coordinates cyclically indexed
starting at 0. For \(v,S\in\DD\) define
\[
 (Cv)_j=v_j+v_{j+1},\qquad (G_Sv)_j=S_jv_{j+1}.
\]
If a vector in \(\ker(C+G_S)\) has a bit equal to one, the next
bit must also be one and the corresponding bit of \(S\) must be
zero. Continuing around the cycle shows that the kernel is trivial
unless \(S=0\), in which case it consists of the two constant strings.

Let \(\gamma=a+\theta s\). The information we initially record
about a word \(w\in W\) is
\[
      M_\lambda(w)=aw+\tau(aw)+\theta sw .
\]
For \(u=(h_0,v,\omega)\in\DD^3\), \(h_0=h_1+\theta h_2\), put
\[
 C_0u=(h_0,Cv,h_0+v_0),\qquad
 C_\lambda' u=(0,G_s v+sh_1+ah_2,\gamma\omega).
\]
In the middle equation we take the bits of \(s\) after its inclusion
in \(\DD\), using the same cyclic basis as for \(v\). The equation
\((C_0+C_\lambda')u=(M_\lambda(w),0,0)\) has the solution
\begin{equation}\label{eq:particular}
 u_w=(M_\lambda(w),\mathbf c_{\tau(aw)},w),
\end{equation}
where \(\mathbf c_e\) is the string with all bits \(e\).
Indeed \(G_s\mathbf c_e=es\),
\(s(aw+\tau(aw))+a(sw)=s\tau(aw)\) and
\(M_\lambda(w)+\tau(aw)=\gamma w\). The purpose of the cyclic
equation is to recover the missing bit \(\tau(aw)\) uniquely when
\(s\ne0\) and with at most two choices otherwise.

To make \emph{all} coefficients linear in the frequency, use the
space \(Y=\DD^3\oplus\DD^3\) and the square system
\begin{equation}\label{eq:matrix}
 \begin{aligned}
 \MM_\lambda(u,u')&=
   \bigl(C_0(\gamma u')+C_\lambda' u,\ \gamma u-\gamma^2u'\bigr),\\
 b_\lambda(w)&=\bigl((M_\lambda(w),0,0),0\bigr).
 \end{aligned}
\end{equation}
Multiplication on triples is componentwise. The coefficients are
binary linear in \(\lambda\), since squaring is binary linear.
When \(\gamma\ne0\), the lower equation with right side zero gives
\(u=\gamma u'\). Hence \(y_w=(u_w,\gamma^{-1}u_w)\) is a solution
of \(\MM_\lambda y=b_\lambda(w)\), linear in \(w\).
Write \(q(y)\) for the \(W\)-component along 1 of the entry
\(\omega\) in the first triple, so \(q(y_w)=w\).

Still assuming \(\gamma\ne0\), for a homogeneous solution we have
\(h_0=0\), \(v\in\ker(C+G_s)\),
and \(\omega\) is then determined by \(v_0\). It follows that
\(\MM_\lambda y=\xi\) has exactly one solution for every
\(\xi\in Y\) when \(s\ne0\), and at most two solutions when
\(s=0,\ a\ne0\). The latter system need not be consistent.

\subsection{Physical addresses and values}

Before splitting off the tag, use the frequency coordinates and
dual labels in the following table. The ordinary evaluation pairings
are understood.
\[
\begin{array}{@{}lcccccc@{}}
 \toprule
 \text{Space}&W^2&Y^*&I^*&Y&\DD^*&\DD\\
 \text{Frequency}&\lambda&\eta_{\rm full}&\sigma&\xi&t&r\\
 \text{Physical label}&\text{address}&y&m&\alpha&U&\alpha_U\\
 \bottomrule
\end{array}
\]
This frequency space has size \(|\DD|^{15}h\).
Fix a channel \(c\) and abbreviate \(\ell=\ell_c,\ d=d_c\).
For a physical label other than its first coordinate, set \(q=q(y)\).
We will assign one address for each extra word \(w\in W\). The
scalar we wish to place there is determined by
\begin{equation}\label{eq:physicalword}
 i=m+w_M+q_M,\quad
 t_{\rm in}=
 \begin{cases}
 w_T,&\ell=0,\\
 w_T+q_T+q_Z,&\ell=1 .
 \end{cases}
\end{equation}
Use \(P_{c,i}(t_{\rm in})\) if all pairs in \(w_A\) outside
\(S_i\triangle Z_c\) vanish, and zero otherwise. Later we will
apply one fixed dilation to this entire channel.

Here are the two inputs to the second character sum. For
\(x_A=((u_j,v_j))_j,\ x'_A=((u'_j,v'_j))_j\), put
\begin{align*}
 B_\ell(x,x')&=\sum_j u_jv'_j+x_N(x'_M)+B_\ell^{\rm tag}(x,x'),\\
 B_0^{\rm tag}(x,x')&=(x_T)_2((x'_T)_1)+(x_Z)_2((x'_Z)_1),\\
 B_1^{\rm tag}(x,x')&=(x_T)_2((x'_Z)_1)+(x_Z)_2((x'_T)_1).
\end{align*}
Write \(\Phi_\ell(x)=B_\ell(x,x)\). The tag parts are respectively
\(q_E(x_T)+q_E(x_Z)\) and \([x_T,x_Z]\).
Let \(\mB_{q,d}\in W\subset\DD\) be \(q\) with its \(N\)-coordinate
replaced by \(d\), and define a binary functional on \(\DD\) by
\[
 \mA_{q,m}(u+\theta v)
       =B_0(q,u)+u_N(m)+B_1(q,v)+v_N(m).
\]
Set \(c_\ell=1\) for \(\ell=0\) and \(c_\ell=\theta\) for \(\ell=1\).
Since \(B_\ell\) ignores the \(N\)-coordinate of its second argument,
\begin{equation}\label{eq:bilinearphase}
       \mA_{q,m}(c_\ell\mB_{q,d})=\Phi_\ell(q)+d(m).
\end{equation}
Both inputs are independent of the extra word \(w\).

Suppress the subscripts on \(\mA,\mB\). Choose as first address
the functional on \(W^2\) given by
\begin{equation}\label{eq:address}
 \begin{aligned}
 \lambda\longmapsto{}&
    \alpha(\MM_\lambda y+b_\lambda(w))+\tau(aw)\\
    &+\alpha_U(c_\ell\gamma^2 U+c_\ell\gamma\mB)
        +\mA(c_\ell\gamma U).
 \end{aligned}
\end{equation}
Every term is binary linear in \(\lambda\), so this specifies a
physical label independently of the frequency at which the table
will later be read. With all other labels fixed, distinct \(w\) give distinct first
addresses.
Indeed, if two words differ by \(\Delta\ne0\), evaluate the difference
of their addresses at \((\Delta^{-1},0)\). The change in the
measurement is \(1+\tau(1)=0\), and the change in the extra bit
is \(\tau(1)=1\). All other terms agree. Thus the assignment
\cref{eq:physicalword} defines an ordinary scalar table, with zeros
at unused addresses.

\subsection{Reading one branch of the Walsh sum}

Take \(\lambda\ne0\). In the unnormalized Walsh sum, summation
over \(\alpha,\alpha_U\) imposes the equations
\[
 \MM_\lambda y+b_\lambda(w)=\xi,\qquad
       c_\ell\gamma^2 U+c_\ell\gamma\mB=r
\]
and contributes \(|Y||\DD|\) by \cref{eq:linear-sum}. The solutions
are
\begin{equation}\label{eq:branch}
 y=\bar y+y_w,\qquad \MM_\lambda \bar y=\xi,\qquad
 U=\mB/\gamma+r/(c_\ell\gamma^2).
\end{equation}
Each choice of \(\bar y\) gives one branch. The set of branches is
common to all channels and independent of \(\sigma,\zeta,w\).
The terms involving \(U\) that remain in the phase are
\[
 \mA(c_\ell\mB)+\mA(r/\gamma)
           +t(\mB/\gamma)+t\bigl(r/(c_\ell\gamma^2)\bigr).
\]
By \cref{eq:bilinearphase} this is
\begin{equation}\label{eq:phase}
 \Phi_\ell(q)+d(m)+L(q)+N(m)
      +t(\mB_{0,d}/\gamma)+t\bigl(r/(c_\ell\gamma^2)\bigr),
\end{equation}
where
\[
 L(q)=\mA_{q,0}(r/\gamma)+t(\mB_{q,0}/\gamma),\qquad
 N(m)=\mA_{0,m}(r/\gamma).
\]
These two linear forms do not depend on the channel. This is why
we used both components of the quadratic extension in \(\mA\).

We next separate the coordinate to which the projections \(\pi_c\)
will be applied. The map
\[
 \iota\colon Z\longrightarrow Y^*,\qquad
             \iota(\zeta)(y)=[\zeta,q(y)_T]
\]
is injective, by surjectivity of \(y\mapsto q(y)_T\) and
nondegeneracy of the polar form. Fix a linear complement \(K'\)
to its image. Decompose \(\eta_{\rm full}=\eta+\iota(\zeta)\) and put
\[
 \rho=(\eta,\xi,t,r)\in
 R_0=K'\oplus Y\oplus\DD^*\oplus\DD .
\]
This is a linear change of frequency coordinates common to all
channels. More explicitly, if \(J\) carries the split frequencies
to the original ones, take the new table at \(v\) to be the old
one at \(v\circ J^{-1}\). Its row at \(f\) is then the old row
at \(Jf\). Since
\(|Y|=|\DD|^6\), it gives the claimed \(|R_0||Z|=|\DD|^{14}\).

Fix a branch and put \(e_0=q(\bar y)\). We have \(q=e_0+w\).
The two tag arguments in \cref{eq:physicalword} suggest translating
the last tag coordinate of \(w\) so that both components of the shift
of \(q\) are identical. More precisely, let
\[
 o=(0,(0,0),0,(e_0)_T+(e_0)_Z),\qquad e_*=e_0+o ,
 \qquad w=x+o,\quad m=i+(e_0)_M .
\]
Now \(q=x+e_*\), the stage is exactly \(i\), and \(t_{\rm in}\)
is \(x_T\) in mode zero and \(x_Z\) in mode one. The restriction
on the ordinary pairs involves just \(x_A\).

For a binary quadratic form \(\Phi\) write
\(\partial_e\Phi(x)=\Phi(x+e)+\Phi(x)+\Phi(e)\).
The two forms in our construction satisfy
\[
        \partial_{e_*}\Phi_0(x)=\partial_{e_*}\Phi_1(x).
\]
Indeed their tag terms both give \([(e_0)_T,x_T+x_Z]\) and the
other terms already agree. Thus the linear form
\[
 \Lambda(x)=\tau(ax)+\eta(y_x)+\partial_{e_*}\Phi_0(x)+L(x)
\]
is common to both modes. Combining \cref{eq:phase} with the remaining
terms \(\tau(aw)+\eta_{\rm full}(y)+\sigma(m)\), we obtain the phase
\begin{equation}\label{eq:separated}
 \sigma((e_0)_M)+C_c+
 \sigma(i)+d_c(i)+N(i)+\Phi_\ell(x)+\Lambda(x)+[\zeta,x_T].
\end{equation}
Here \(C_c\) is independent of \(i,\sigma,x\). For clarity, its terms
are the constant parts of the substitutions,
\begin{align*}
 C_c={}&\eta(\bar y)+\tau(ao)+\eta(y_o)+[\zeta,(e_0)_T]
                   +\Phi_\ell(e_*)+d_c((e_0)_M)\\
      &+L(e_*)+N((e_0)_M)+t(\mB_{0,d_c}/\gamma)
                   +t\bigl(r/(c_\ell\gamma^2)\bigr).
\end{align*}
In particular \(\Lambda\) and \(N\) are independent of
\(c,\sigma,\zeta\).

\subsection{Factoring the signs and the gains}

Decompose the common form as
\[
 \Lambda(x)=\lambda_A(x_A)+[u,(x_M,x_N)]
                               +[\beta,x_T]+[\nu,x_Z] .
\]
The effective input tag will be \(\beta+\zeta\). When \(s\ne0\)
the branch is unique, so \(\beta\) depends only on \(\lambda,\rho\).
For fixed \(i\), sum over the parts of \(x\) in \cref{eq:separated}.
\begin{itemize}
\item Each free ordinary pair contributes \(2\e(\alpha\alpha')\)
if the linear phase on it is \(\alpha u_j+\alpha'v_j\).
For a set \(S\) denote the product of the signs by
\(\varepsilon_A(S)\). The factor is
\(2^{|S_i\triangle Z_c|}\varepsilon_A(S_i)\varepsilon_A(Z_c)\),
since repeated signs square to one.
\item The pair \((x_M,x_N)\) gives \(h\e(q_I(u))\).
\item In mode zero, summing over \(x_Z\) gives
\(|E|\e(q_E(\nu))\), leaving
\(\rd_0(P_{c,i},\beta+\zeta)\) from \(x_T\).
In mode one, the coefficient of \(x_T\) is the polar pairing with
\(x_Z+\beta+\zeta\). The sum forces \(x_Z=\beta+\zeta\) and gives
\(|Z|\e([\nu,\beta+\zeta])\rd_1(P_{c,i},\beta+\zeta)\).
\end{itemize}
Put \(G_0=|E|,\ G_1=|Z|\). After division by \(|\freq|\), the row
contributed by this branch, before the final dilation, is
\begin{equation}\label{eq:extracted}
 A_c\,\varrho(\sigma)\,\omega_c
      \sum_{i\in I}\epsilon_i\,\e(\sigma(i)) v_{i,c}(\beta+\zeta),
 \qquad A_c=\frac{|Y||\DD|hG_{\ell_c}}{|\freq|g_c}
            =\frac{G_{\ell_c}}{|\DD|^8g_c}.
\end{equation}
The stage sign is \(\epsilon_i=\varepsilon_A(S_i)\e(N(i))\).
The marker sign is \(\varrho(\sigma)=\e(\sigma((e_0)_M))\).
The character \(\e(d_c(i))\) is already included in \(v_{i,c}\).
The remaining sign
\[
 \omega_c=\e(C_c+q_I(u))\,\varepsilon_A(Z_c)
 \begin{cases}
  \e(q_E(\nu)),&\ell_c=0,\\
  \e([\nu,\beta+\zeta]),&\ell_c=1
 \end{cases}
\]
is independent of both \(i\) and \(\sigma\).

\begin{proof}[Proof of \cref{prop:chart}]
Dilate all entries of channel \(c\) by \(A_c^{-2/p}\).
In a pairing within that channel, \cref{eq:hom} cancels the factor
\(A_c^2\). For two markers at the same branch the sum of pairings
from \cref{eq:extracted} is therefore
\[
 \varrho(\sigma)\varrho(\sigma')
       \sum_{i\in I}T\e((\sigma+\sigma')(i))
           =hT\ind{\sigma=\sigma'} .
\]
Here we used orthogonality of the profile, including its diagonal.
This proves (i) since there is just one branch when \(s\ne0\).
A nonzero row in a channel requires at least one nonzero summand in
\cref{eq:extracted}, proving the claimed support condition.

At \(s=0,\ a\ne0\) the same calculation gives energy \(T_0\) for
each branch separately. There are at most two. All measures have
mass zero, so \cref{eq:negative} applied to the difference gives
\(Q_p(u+v,u+v)\le2Q_p(u,u)+2Q_p(v,v)\).
This proves the bound \(4T_0\).

Finally at \(\lambda=0\) the first address contributes no phase.
For fixed \(y,m\), the distribution of assigned scalars over \(w\)
is independent of \(y,m\). Indeed translate \(w_M\) by \(m+q_M\)
and in mode one also translate \(w_T\) by \(q_T+q_Z\). The resulting
values, before the fixed channel dilation, are
\(P_{c,w_M}(w_T)\) subject to the restriction on
\(w_A\). Unused addresses contribute zero anchored mass. The sum
over \(w\) is thus constant in the other physical labels. Character
orthogonality kills every nontrivial frequency over \(\lambda=0\).
At the full zero frequency the row itself need not vanish, but its
entry in the distance spectrum is zero by definition.
\end{proof}

\section{Completing the construction below two}\label{sec:lowcount}

We have local tables with a single exceptional line \(s=0\).
We first prevent collisions on this line. We will then distribute
copies of the local spectrum over a larger space so that the cap
\(4T_0\) on that line is enough to guarantee an upper bound equal to
the desired final energy.

\subsection{Protecting the exceptional line}

Write \(G=I^*\), \(X=W^2\oplus R_0\oplus G\), so that
\(\freq=X\oplus Z\). Use \cref{lem:field} with markers \(g\in G\)
and aligned word
\[
                (a,s,\rho,\sigma+g).
\]
Designate \(d=\bits(G\oplus Z)\) bits of \(s\) and let the additional
word be \((g,\zeta)\). This fits because
\(\bits W=2(|\pairs|+\log_2 h+\bits Z)\).
Use any lifting field of order \(K\) with
\begin{equation}\label{eq:lowerK}
       \log_2 K\ge\bits X+\bits Z+d^2 .
\end{equation}
Set \(V_0=K^2|Z|\). There are \(\kappa\) groups with
\(hK^2/8\le\kappa|X|\le hK^2\).

Consider two nonzero inputs whose two field components coincide.
We know that \(a,s,\rho,\sigma+g\) coincide. If \(s=0\), the
additional word also coincides. Recovery in \cref{lem:field}(iii)
then gives the very same group and input. If \(s\ne0\) and the last
word \(\zeta\) coincides, distinct groups must have different \(g\),
hence different \(\sigma\). Their mixed pairing is zero by
\cref{eq:markerGram}.

In channel \(c\) replace the last component by \(\pi_c\zeta\).
This projection preserves injectivity within a group, by the first
component of the field lift. To check the other condition of
\cref{lem:operations}(iii), it suffices to consider \(s\ne0\).
If both rows in the channel are nonzero, their effective tags
\(\zeta+\beta,\zeta'+\beta\) belong to its support. They have the
\emph{same} offset, since \(\beta\) depends only on \(\lambda,\rho\).
Linearity and \(\pi_c\zeta=\pi_c\zeta'\) give equality of their
projected effective tags, so injectivity on the support gives
\(\zeta=\zeta'\). This proves that the projected tables realize
\cref{eq:spectrum}. Their total cost is
\(K^2\sum_c |U_c|\le M V_0\).

\subsection{Two families of graphs}

Keep the group indices fixed and write \(Z_0=R_0\oplus G\oplus Z\).
Enlarge the frequency space from \(W^2\oplus Z_0\) to
\(\DD^2\oplus Z_0\), leaving \(Z_0\) unchanged in every map below.
Regard the old pair as \(z=a+\theta s\in\DD\). Its exceptional
line is \(W\subset\DD\).
Take \(c_0=1,c_1=\theta,c_2=1+\theta\) and let
\[
             O=c_0 W\cup c_1 W\cup c_2 W .
\]
These are three distinct \(W\)-lines, meeting only at zero, so
\(|O|\le3Q\). Use one graph \(X_u\) for each \(u\notin O\) and, independently,
one graph \(Y_v\) for each \(v\notin O\),
\[
      X_u=\{(x,ux):x\in\DD\},\qquad
      Y_v=\{(x,vx^2):x\in\DD\}.
\]
For each of the three \(c_l\), push a copy of the local spectrum to
\(X_u\) via \(x=(u/c_l)z\), and to \(Y_v\) via \(x=(c_l/v)z\).
All maps are binary linear injections. Give each copy weight \(1/3\)
by \cref{lem:operations}. The contribution of a copy off its graph
is zero.

\begin{lemma}\label{lem:cover}
The resulting spectrum is at most \(2T_0\) everywhere. It equals
\(2T_0\) unless the first two coordinates lie in
\begin{equation}\label{eq:omit}
 \{(0,y):y\in\DD\}\ \cup\
       \bigcup_{u\in O} X_u\ \cup\ \bigcup_{v\in O}Y_v .
\end{equation}
\end{lemma}
\begin{proof}
At \(xy\ne0\) the only possible slopes are
\(u=y/x,\ v=y/x^2\), so \(v=u/x\) and \(u=vx\).
If a copy on \(X_u\) is exceptional, then \(x=(u/c_l)a\) for
some \(a\in W^\times\). Thus \(v=c_l/a\in O\). Similarly, an
exceptional copy on \(Y_v\) forces \(u=c_la\in O\).
If both slopes are retained, all six copies are regular and their
sum is \(2T_0\). If just one slope is retained, at most one of its
three copies is exceptional, since the other nonzero slope belongs
to at most one of the three lines. The sum is then at most
\((4T_0+T_0+T_0)/3=2T_0\). If neither slope is retained, the sum
is zero. At \(x=0,\ y\ne0\) there is no graph through the point.
At the origin every copy has zero spectrum by \cref{prop:chart} and
the zero-frequency convention. Finally \(y=0,\ x\ne0\) gives only
omitted slopes.
\end{proof}

\subsection{The final count}

There are at most \(6|\DD|\) copies. The number of possible deficits
is at most \(|\DD|(1+6Q)|Z_0|\), by \cref{eq:omit}.
Since \(|X||Z|=Q^2|Z_0|\) and \(h\le Q\), the upper count in the
field lift gives
\[
             \kappa Q|Z_0|=\frac{\kappa|X||Z|}{Q}
                      \le\frac{hV_0}{Q}\le V_0 .
\]
By \cref{lem:repair}, completing the spectrum to \(2T_0\) costs at
most \(14|\DD|V_0\) coordinates. The common distance power is
\(2T_0|\DD|^2|Z_0|\). After padding,
\begin{equation}\label{eq:lowcount}
 n=(6M+14)|\DD|V_0,\qquad
 m=\kappa|\DD|^2|Z_0|=\kappa|X||\DD||Z|
       \ge\frac{h|\DD|V_0}{8}.
\end{equation}
At equality in \cref{eq:lowerK}, the binary logarithm of this
dimension is \(O_p(h)\). Indeed \(\bits Z=2\bits E=O_p(\sqrt h)\),
\(\bits W=O_p(h)\) by \cref{eq:packing},
\(\bits R_0\le14\bits\DD\), and
\(d^2=(\log_2 h+\bits Z)^2=O_p(h)\).
Increasing \(\log_2 K\) by one multiplies \(n\) by four.
Thus \cref{lem:count}, with \(C=8(6M+14)\), proves
\cref{thm:log} for \(1\le p<2\) over the reals after rescaling
to unit distance.

\subsection{Rational coordinates at the endpoint}

\begin{proposition}\label{prop:rational}
Every finite equilateral set in \(\ell_1^n\) has a unit-equilateral
realization in \(\Q^n\) of the same cardinality.
\end{proposition}
\begin{proof}
Write the points as \(x_i\) with common distance \(D>0\).
Let \(V\subseteq\R\) be the rational linear span of their coordinates
and \(D\). Choose a basis over \(\Q\). Sending its elements to
sufficiently close rational numbers gives a rational linear map
\(\phi\colon V\to\Q\) strictly positive on \(D\) and all the nonzero
numbers \(|x_{i\nu}-x_{j\nu}|\). Indeed these are only finitely many
strict linear inequalities on the images of the basis and they hold
at the original real values. Consequently
\[
 |\phi(x_{i\nu})-\phi(x_{j\nu})|
        =\phi(|x_{i\nu}-x_{j\nu}|).
\]
After summation the distance is \(\phi(D)>0\) for every distinct
pair. Divide all the coordinates by this rational number.
\end{proof}

In particular, a set of the maximum size \(e_1(n)\) can be
realized over the rationals. The argument preserves every finite
cardinality that occurs over the reals.

\section{A fixed core for the higher exponents}\label{sec:core}

From here through \cref{sec:highcount}, fix an integer \(k\) and
a real number \(p\) with
\[
       k\ge1,\qquad 4k<p<4k+2,\qquad r=2k,\qquad m=\lfloor p\rfloor .
\]
We start afresh with the letters denoting size parameters. In this
range \(Q_p\) takes both signs on measures of mass zero. For example
the equal mixture of \(D_1,D_{-1}\) has energy \(2-2^{p-1}<0\).
So the estimate for two branches in \cref{prop:chart} is no longer
available. The change of sign also creates an opportunity. We can
make the total contribution of a class of exceptional frequencies
\emph{negative}, then exploit this after averaging over a fixed
finite field.

Here is the plan. We first build a fixed scalar table whose normalized
row is the same positive-energy measure \(\tau\) at a fraction
at least \(15/16\) of the frequencies. This measure has enough vanishing moments that its widely
separated dilates can be adjusted to be exactly orthogonal.
Additional coordinates will select the individual adjustments and
control the exceptional frequencies. When a test fails and the local
word is nonzero, at most one stage will survive in that block.
Both the stage and the magnitude of its coefficient
will be common to a class of field multipliers. This lets us use
a negative bound on the sum over the class. At the zero word several
stages can survive, so we bound their combined energy separately.

\subsection{A product with vanishing moments}

For positive \(x,y\) define
\[
 T_r(x,y)=\sum_{j=0}^r(-1)^j\binom pj x^{p-j}y^j,\qquad
 K_r(x,y)=T_r(x,y)+T_r(y,x)-|x-y|^p .
\]
We will need two facts,
\begin{equation}\label{eq:kernel-high}
 |K_r(x,y)|\le C_p (xy)^{p/2},\qquad
 K_r(1,1)=2(-1)^r\binom{p-1}r>6 .
\end{equation}
For the first, take \(x\ge y\) and put \(z=y/x\). After division
by \(x^p\), the difference of \(T_r(x,y)\) and the distance power
is \(O_p(z^{r+1})\) by Taylor's theorem for \((1-z)^p\) on
\([0,1]\). The remaining powers are \(z^{p-j}\), \(j\le r\).
Both \(r+1\) and \(p-r\) exceed \(p/2\). For the second fact use
Pascal's identity in the alternating sum. Since \(r\) is even and
\(p>2r\), we have \(\binom{p-1}r>\binom{2r-1}r\ge3\).

Let
\[
 \mathcal V=\{\min(j,p-j):j=0,1,\ldots,m\}\setminus\{0\}.
\]
This is a set of distinct real exponents in \((0,p/2)\). Equality
with \(p/2\) would require \(p\) to be an even integer. Also
\(1\in\mathcal V\). Choose a power of two \(B>16|\mathcal V|+2048\).
For another power of two \(J\ge2\), to be fixed sufficiently large,
give each \(v\in\mathcal V\) the three choices in this table.
\begin{equation}\label{eq:three}
 \begin{array}{c|ccc}
   \text{location} & 1 &(2/J)^{1/v} &(1/(J-1))^{1/v}\\
   \text{coefficient} & 1 &-J & J-1
 \end{array}
\end{equation}
The total mass and the \(v\)-moment vanish. Form a signed measure
\(\Lambda\) by taking one choice in every factor and multiplying
their locations and their coefficients. Sum over all such choices.
If \(M_t=\int x^t\,\dd\Lambda(x)\), factorization gives
\begin{equation}\label{eq:paired}
                 M_j M_{p-j}=0\qquad(j=0,1,\ldots,m).
\end{equation}
For \(j=0\) this uses zero mass. When \(p=4k+1\), we have
\(\mathcal V=\{1,\ldots,2k\}\). The two end terms \(j=0,p\)
vanish by \(M_0=0\), and each interior pair has one exponent in
this set.

Put \(t_v=J(2/J)^{p/(2v)}\) and
\(H=\prod_{v\in\mathcal V}(1+2t_v+(Bt_v)^2)\).
Since \(v<p/2\), each \(t_v\) tends to zero with \(J\), so \(H\to1\).
The sum of the absolute coefficients times the \(p/2\)-powers of the
locations, counting repetitions separately, is at most
\(\prod_v(1+2t_v)\le H\). By \cref{eq:paired} the two Taylor
polynomials contribute zero to the double sum against \(\Lambda\).
In the sum of \(K_r\), the choice of the first entry in every
factor gives \(K_r(1,1)\) when paired with itself. By
\cref{eq:kernel-high} all remaining terms together give
\[
 \left|Q_p(\Lambda,\Lambda)-K_r(1,1)\right|\le C_p(H^2-1).
\]
Fix \(J\) so large that \(H\le11/10\) and
\(Q_p(\Lambda,\Lambda)>6\). Both \(B\) and \(J\) are independent
of the eventual number of stages.

\subsection{Realization on a product of planes}\label{sec:planes}

Take a field \(L\) of order \(BJ\) and a set \(S\subset L\)
of \(J\) slopes containing 0 and 1. Use one plane \(L^2\) per
factor \(v\in\mathcal V\), with the frequency \(f_v=(f_{v,1},f_{v,2})\)
paired with \((x,y)\) by \(\Tr(f_{v,1}x+f_{v,2}y)\).
At the origin put the first location in \cref{eq:three}.
At points \((x,ax)\) with \(x\ne0,\ a\in S\) put the second
location, and elsewhere the third. Multiply the values across
the factors to form one positive table \(P\).

Denote the product frequency space by \(Y\), its size by \(N\),
and fix a binary linear identification with a field of order \(N\).
We use its multiplication only later. For any scalar table \(V\)
on \(Y^*\) abbreviate \(\mu_V(\gamma)\) from \cref{eq:row} by
\(\wa V(\gamma)\), and set
\(g_V(\gamma)=Q_p(\wa V(\gamma),\wa V(\gamma))\).
In these local computations we include the actual row at zero.
We will call it the \emph{histogram}, since it is the mean of the
anchored point masses at the entries of the table.

Say that a core frequency is \emph{regular} if
\[
 f_{v,1}+a f_{v,2}\ne0\qquad(v\in\mathcal V,\ a\in S).
\]
Write \(\good\) for the regular set and
\(\irr=Y\setminus(\good\cup\{0\})\) for the nonzero irregular set.
The union bound gives \(|\good|\ge(1-|\mathcal V|/B)N\ge15N/16\).
Also \(0\notin\good\) and \(N\ge2048\).
At a regular frequency the character sums over the three parts of
each plane are \(1,-J,J-1\). Indeed the sum on each punctured
marked line is \(-1\) and the total is zero.
These are the coefficients in \cref{eq:three}. Multiplying over
the planes gives \(\Lambda\) before normalization. The anchor
contributes nothing because the frequency is nonzero. In particular
\begin{equation}\label{eq:regular}
 \wa P(\gamma)=\tau:=N^{-1}\Lambda\quad(\gamma\in\good),
 \qquad E:=Q_p(\tau,\tau)>6/N^2 .
\end{equation}
For later use, fix distinct \(A,A'\in\irr\) with \(A+A'\in\good\).
To obtain them take any \(f\in\good\) and set
\[
 A_v=(0,f_{v,1}+f_{v,2}),\qquad
 A'_v=(f_{v,1},-f_{v,1}).
\]
The slopes 0 and 1 show that these are nonzero irregular vectors
whose sum is \(f\).

\subsection{Negative energy at exceptional frequencies}

In each plane both small entries have absolute value at most
\((2/J)^{1/v}\). Consequently
\[
 \sum_{z\in Y^*}|P(z)|^p
     \le\prod_v\bigl(1+(BJ)^2(2/J)^{p/v}\bigr)\le H\le11/10.
\]
Expanding the squares and summing the frequency character gives
the Parseval identity
\begin{equation}\label{eq:parseval}
 \sum_{\gamma\in Y}g_P(\gamma)=\frac2N\sum_z|P(z)|^p
                                  \le\frac{11}{30}NE .
\end{equation}
For \(x,y\ge0\) the expression in \cref{eq:anchor} is nonnegative
and at most \(x^p+y^p\). Applying these two bounds to the mean row
gives \(0\le g_P(0)\le(11/30)NE\). We have derived the latter
bound separately because the other summands of \cref{eq:parseval}
can be negative.

For \(a>0\) set
\[
 e_a=(D_a+D_{-a})/2,\qquad o_a=(D_a-D_{-a})/2 .
\]
A two-point computation gives
\begin{equation}\label{eq:signenergy}
 Q_p(o_a,o_a)=2^{p-1}a^p,\qquad
 Q_p(e_a,e_a)=-\kappa_p Q_p(o_a,o_a),\qquad
 \kappa_p=1-2^{2-p}>3/4 .
\end{equation}
Use a second table \(U(z)=a\chi_A(z)\), choosing \(a\) so that
\(g_U(A)=NE/2\). Its only nonzero rows are \(o_a\) at \(A\)
and \(e_a\) at zero. In particular it vanishes at all regular
frequencies. From \cref{eq:regular,eq:parseval,eq:signenergy} we get
\begin{equation}\label{eq:reserve}
 \begin{aligned}
 \sum_{\gamma\in\irr}(g_P+g_U)(\gamma)
    &\le (11/30-15/16+1/2)NE<-20E,\\
 (g_P+g_U)(0)&\le(11/30-3/8)NE<-8E .
 \end{aligned}
\end{equation}
The two inequalities have different uses. The first is a bound
on a sum which will arise by multiplying a nonzero frequency by
all field units. At frequency zero the orbit is a singleton, so
we need the second bound as well.

\section{Orthogonal dilates and their selectors}\label{sec:selectors}

For an integer \(s\ge0\) we will combine \(h=2^s\) stages, numbered
\(0,\ldots,h-1\).
The scale ratio \(R>1\) can be chosen arbitrarily large in the
next steps. All lower thresholds on it will be independent of
\(s\). In the last step we will choose \(R^p\) to be a particular
integer so that character sums supply the required powers.

\subsection{Solving for the dilates}\label{sec:purescale}

Let \(g(t)=Q_p(\tau,\dil_t\tau)\). The paired moment identities
\cref{eq:paired} give rapid decay of the interaction of two dilates.
For all \(0<t\le4\),
\begin{equation}\label{eq:highdecay}
                 |g(t)|\le C t^{m+1}.
\end{equation}
Indeed all locations in the presentation of \(\Lambda\) are strictly
positive. For sufficiently small \(t>0\), every ratio \(ty/x\)
of two such locations is at most \(1/2\). In the expansion of
\(x^p(1-ty/x)^p\) through degree \(m\), the sum of the coefficient
of \(t^j\) is a constant times \(M_{p-j}M_j=0\).
There are finitely many terms and the Taylor remainder is
\(O(t^{m+1})\). Increase \(C\) on the remaining compact interval.
For the odd integer \(p=4k+1\) this polynomial is exact near
zero. Thus \(g(t)=0\) for all sufficiently small positive \(t\),
and the pure dilates at powers of a sufficiently large ratio are
already pairwise orthogonal.

For \(p=5\) one can see this cancellation on four sites. Take
\[
 \mu=\delta_1-3\delta_2+3\delta_3-\delta_4,\qquad
 Q_5(\mu,\mu)=2(15-6\cdot2^5+3^5)=132 .
\]
Summing against \(\mu\) takes a third finite difference up to sign,
so the moments of orders \(0,1,2\) vanish. For \(0<t\le1/4\)
every difference \(x-ty\) on the support is nonnegative. Each
monomial in \((x-ty)^5\) has degree at most two in \(x\) or in \(y\),
so its double sum against \(\mu\) vanishes. Thus the dilates
\(\dil_{4^i}\mu\), \(i\ge0\), are pairwise orthogonal. The row
\(\tau\) from \cref{sec:core} meets an additional requirement.
In a single scalar table, at least \(15/16\) of the Walsh rows must
equal \(\tau\).

For general \(p\) in the interval, the finite sum for \(g\) contains
only multiples of
\(|x-ty|^p\), so \(g\) is continuously differentiable. Symmetry gives \(g(t)=t^p g(1/t)\) for \(t>0\). Thus
\(g'(1)=pE/2>0\).

Fix an integer \(c\ge1\). Write \(l\prec i\) when
\(0\le l<i\) and \(l\equiv i\pmod c\). For variables \(x_{il}\)
with \(l\prec i\) or \(l=i\), define
\begin{equation}\label{eq:highrow}
 A_l(x)=\dil_{R^l(1+x)}\tau,\qquad
 \sigma_i=A_i(x_{ii})+\sum_{l\prec i}\bigl(A_l(x_{il})-A_l(0)\bigr).
\end{equation}

\begin{lemma}\label{lem:highsolve}
There exist \(a_0\in(0,1/2]\) and \(R_0>1\) depending only on
the fixed core and \(p\) such that for every \(R\ge R_0\) and all
\(h,c\) we can choose the variables in \([-a_0,a_0]\) with
\begin{equation}\label{eq:highGram}
 Q_p(\sigma_i,\sigma_l)=\ind{i=l} R^{pi}E
                        \qquad(i\equiv l\pmod c).
\end{equation}
We can require \(3/4\le(1+x)^p\le5/4\) throughout this interval.
\end{lemma}
\begin{proof}
By homogeneity the derivative in the next display is
\((1+y)^{p-1}g'((1+x)/(1+y))\). By continuity and
\(g'(1)=pE/2\), take \(a_0\) small enough for
the stated power bounds and for
\[
 \partial_x Q_p(\dil_{1+x}\tau-\tau,\dil_{1+y}\tau)
                   \ge pE/4\qquad(|x|,|y|\le a_0).
\]
For \(l\le i\) in the same class, divide
\(Q_p(\sigma_i,\sigma_l)-\ind{i=l}R^{pl}E\) by \(R^{pl}\).
The term using scale \(l\) in each row, including the target
subtraction, is
\[
 \begin{cases}
  ((1+x_{ll})^p-1)E,&i=l,\\
  Q_p(\dil_{1+x_{il}}\tau-\tau,\dil_{1+x_{ll}}\tau),&i>l .
 \end{cases}
\]
On the two faces of its variable it has the desired signs with
margin at least
\[
 d=\min\{(1-(1-a_0)^p)E,\ ((1+a_0)^p-1)E,\ a_0pE/4\}>0 .
\]
For the second line this follows by integrating the derivative
from zero.

Let \(\rho=R^{p-m-1}\), which tends to zero. By homogeneity and
\cref{eq:highdecay}, uniformly on the box,
\[
 |Q_p(A_b(x),A_f(y))|
    \le C_0 R^{p\min(b,f)}\rho^{|b-f|}.
\]
Indeed factor out the radius at the larger index and apply
\cref{eq:highdecay} at a ratio at most \(3R^{-|b-f|}\).
In the expanded pairing the scale \(f\) in the second row satisfies
\(f\le l\). Accounting for the differences of two terms at a scale
and dividing by \(R^{pl}\) gives the bound
\(4C_0\rho^{|b-f|+l-f}\), since \(R^{-p}\le\rho\).
Except at \((b,f)=(l,l)\), the sum of these powers of \(\rho\)
is at most \(16\rho\) when \(\rho\le1/2\). For \(f=l\) sum the
two geometric tails, and for \(f<l\) bound the sum in \(b\) by
\(1+2\rho/(1-\rho)\), then sum \(\rho^{l-f}\).
Thus \(64C_0\rho\le d\) suffices for the requisite face signs.
All equations are continuous. Apply \cref{lem:box} to the full
family, including the variables \(x_{ii}\) that fix the norms.
\end{proof}

\subsection{Storing the corrections on disjoint sets}\label{sec:slots}

The difference in \cref{eq:highrow} calls for two copies with
opposite signs. We will implement each sign as a character sum over
a separate set of physical labels. The bits of the gap \(i-l\)
supply enough different sets.

Take an integer \(u\ge0\), to be fixed below, and put
\[
 V_b=\F^{u+1+b},\quad W_b=V_b\oplus V_b^*,\quad q_b=|W_b|=4^{u+1+b},
 \qquad Z=\prod_{b=0}^s W_b .
\]
We call \(\zeta\in Z\) the selector frequency, and write \(z_b\in W_b^*\)
for the physical coordinate in slot \(b\). There are \(s+2\) collections
of tables, called charts, indexed by \(0\le j\le s+1\). In chart zero
no slot is omitted. Chart \(j>0\) is independent of the physical
coordinate \(z_{j-1}\), so its rows have support in
\(S_j=\{\zeta:\zeta_{j-1}=0\}\). Put \(S_0=Z,\ M_j=|S_j|\).
Call the slots \(b\ge j\) the upper slots of chart \(j\), and let
\(P_j\) be their number. A word is \emph{ordinary} on this chart if
it is in \(S_j\) and all its upper slots are nonzero. Every word is
ordinary on exactly one chart. Its index is one plus the last
position of a zero, or zero if there is no zero.

On chart \(j\) use \(c_j=2^j\) disjoint copies of the channels, one
per residue class of stages modulo \(c_j\). Each stage uses its own
residue copy and is identically zero on all the others. The cost of
these copies will be controlled by
\begin{equation}\label{eq:selcost}
 \begin{aligned}
 \sum_j c_j M_j
    &= |Z|\left(1+\sum_{b=0}^s 2^{b+1}/q_b\right)
       \le(1+4^{-u})|Z|\le2|Z|,\\
 \sum_j c_j(2 M_j+P_j)&\le6|Z|,\qquad
 \bits Z\le 2(u+1)(s+1)^2 .
 \end{aligned}
\end{equation}
Indeed \(P_j\le M_j\). For each upper slot take a word nonzero
only there. These are \(P_j\) distinct elements of \(S_j\). The last estimate
follows by summing \(2(u+1+b)\).

For any subset \(D\) of the upper slots, use the physical pattern
where the nonzero coordinates among the non-omitted slots are
exactly those in \(D\). An omitted slot is free. At a supported
\(\zeta\) the normalized character sum on this pattern equals
\(b_D(\zeta)/M_j\), where
\begin{equation}\label{eq:pattern}
            b_D(\zeta)=\prod_{b\in D}(q_b\ind{\zeta_b=0}-1).
\end{equation}
Outside \(S_j\) the sum over the free omitted coordinate is zero.
On ordinary words the numerator is
\((-1)^{|D|}\). Distinct patterns are disjoint.

Apply \cref{lem:highsolve} on chart \(j\) with \(c=c_j\).
Keep this choice of the \(x_{il}\) fixed for every core frequency
and every subsequent copy of this chart.
For \(l\prec i\), the gap \(d=i-l\) is divisible by \(2^j\)
and is less than \(2^s\). The nonzero bits of \(2d\) are strictly
above \(j\) and at most \(s\). Take their positions as one pattern
and insert position \(j\) for a second. Label them \(D_{d,+},D_{d,-}\)
according to their signs on ordinary words. Both are nonempty.
Erasing position \(j\) recovers \(2d\), so all these patterns are
distinct for a fixed stage. For example, in chart \(j=1\) a gap of 6 uses the positions
\(\{2,3\}\) of \(12\) for the positive pattern, and
\(\{1,2,3\}\) for the negative one. In general
\(\sum_{b\in D_{d,\pm}}2^b\le 2d+2^j\le3d\).
For all supported selectors we have
\begin{equation}\label{eq:patternsize}
 |b_{D_{d,\pm}}(\zeta)|\le B_0^d,\qquad B_0=(4^{u+1})^3 ,
\end{equation}
since \(q_b\le(4^{u+1})^{2^b}\). If there is no earlier stage
in the class we use just the empty pattern.

\subsection{The two core channels}

The frequency space of each local table is now \(Y\oplus Z\).
The following assignments use the physical input on \(Y^*\) for
the functions \(P,U\), with the pattern selected on \(Z^*\).
Within its own residue copy, stage \(i\) uses the entries
\begin{center}
\begin{tabular}{@{}lll@{}}
\toprule
Pattern & Primary channel & Reserve channel\\
\midrule
\(\varnothing\) & \((1+x_{ii})P\) & \((1+x_{ii})U\)\\
\(D_{d,+}\), \(d=i-l,\ l\prec i\) & \(R^{-d}(1+x_{il})P\) & \(0\)\\
\(D_{d,-}\), \(d=i-l,\ l\prec i\) & \(R^{-d}P\) & \(0\)\\
All others & \(0\)& \(0\)\\
\bottomrule
\end{tabular}
\end{center}
Multiply every entry by \(M_j^{2/p}\). To keep track of this
normalization let
\begin{equation}\label{eq:isometry}
       \mathcal A_b\mu=b^{-1}\dil_{b^{2/p}}\mu\quad(b>0).
\end{equation}
This map preserves \(Q_p\) on pairs of measures and commutes with
all dilations.

At \(\zeta\in S_j\) the primary row is \(\mathcal A_{M_j}\)
applied to
\begin{equation}\label{eq:primary}
 \begin{aligned}
 &\dil_{1+x_{ii}}\wa P(\gamma)\\
 &\quad+\sum_{l\prec i}\bigl(
 b_{D_{d,+}}(\zeta)\dil_{R^{-d}(1+x_{il})}\wa P(\gamma)
       +b_{D_{d,-}}(\zeta)\dil_{R^{-d}}\wa P(\gamma)\bigr),
           \qquad d=i-l .
 \end{aligned}
\end{equation}
The reserve row is \(\mathcal A_{M_j}\dil_{1+x_{ii}}\wa U(\gamma)\).
These identities follow by summing each physical pattern separately,
which is legitimate because the patterns are disjoint and \(D_0=0\).
For regular \(\gamma\) and ordinary \(\zeta\) the reserve vanishes.
Dilating the primary row once by \(R^i\) gives precisely
\(\mathcal A_{M_j}\sigma_i\) by \cref{eq:highrow}. Different residue
classes have disjoint channels, so we have orthogonality of all
stages at these frequencies.

\section{Controlling the exceptional rows}\label{sec:aux}

There are three kinds of exceptional words. The core frequency may be
irregular, the selector may have a zero in an upper slot, or the core
frequency may be zero. We treat the first by \cref{eq:reserve},
the second with one auxiliary channel per upper slot, and the third
by a bound on mixtures of histograms. The estimates have to hold
before any stage is chosen by the final character sums.

\subsection{Perturbations of the core energies}

For a finite presentation \(\mu=\sum_t c_tD_{x_t}\) with
\(|x_t|\le L_0\), write \(w_1(\mu)=\sum_t |c_t||x_t|\).
We use this bound for the chosen presentation before combining
coincident atoms. For \(|x|,|y|\le L_0\) we have
\begin{equation}\label{eq:dipole}
 |Q_p(D_x,D_y)|\le C(L_0)|x||y|,\qquad C(L_0)=4p(2L_0)^{p-2}.
\end{equation}
To see this, suppose \(|x|\le|y|\). On \([-2|y|,2|y|]\)
the derivative of \(|t|^p\) has absolute value at most
\(2p(2L_0)^{p-2}|y|\). Apply this estimate between \(0,x\) and
between \(y,y-x\) in \cref{eq:anchor}. In particular, factoring
out the larger scale, for \(0<a\le b\) we have
\begin{equation}\label{eq:mixed}
 |Q_p(\dil_a\mu,\dil_b\nu)|
   \le C(L_0)w_1(\mu)w_1(\nu)\,a b^{p-1}
\end{equation}
when the original two presentations have radii at most \(L_0\).

Now take \(L_0>0\) bounding all entries of \(P,U\) in absolute value.
Their normalized rows have radius and first weight at most \(L_0\).
Work inside the isometry \(\mathcal A_{M_j}\) in \cref{eq:primary}.
Take \(\lambda=B_0/R\le1/2\), \(R\ge2\).
The leading term has radius and first weight at most \(2L_0\).
Each term of gap \(d\) has first weight at most \(2L_0\lambda^d\)
by \cref{eq:patternsize}, and there are two such terms per gap.
Thus the whole sum after the leading term has first weight at most
\(8L_0\lambda\). The input to \(\mathcal A_{M_j}\) has radius at most
\(2L_0\) and first weight at most \(6L_0\). These bounds include the reserve row, which
has no corrections.

It follows from \cref{eq:dipole} that changing the primary row from
its leading term to the full expression changes the diagonal by at
most
\[
           \Delta=C(2L_0)(8L_0\lambda)(8L_0).
\]
Indeed pair the change with the sum of the full and leading rows.
For the two core channels together, the energy at a supported word
is therefore at most
\begin{equation}\label{eq:combined}
        (1+x_{ii})^p(g_P+g_U)(\gamma)+\Delta .
\end{equation}
Choose \(R\) large enough that \(N\Delta\le E/2\).
By \cref{eq:reserve} and the power bounds in \cref{lem:highsolve}
the following three bounds hold at every supported selector and
every stage.
\begin{enumerate}[label=\textup{(\roman*)}]
\item At each \(\gamma\in\good\) the combined energy is at most \(2E\).
\item The sum over \(\gamma\in\irr\) is at most \(-E\).
\item At \(\gamma=0\) the combined energy is at most \(-E\).
\end{enumerate}
In (ii) the leading factor is common to all the summands.
For two stages in the same chart, the isometry is common to both
rows and commutes with dilation. Thus by \cref{eq:mixed}, for
either channel the pairing of the two histograms after dilations
by \(0<a\le b\) has absolute value
at most \(C_{\rm core} a b^{p-1}\), where \(C_{\rm core}=C(2L_0)(6L_0)^2\).
This constant is independent of the number of stages.

\subsection{An auxiliary table for a zero selector slot}

Set \(D=2|\good|E\), and choose \(a_*>0\) so that
\[
 Q_p(e_{a_*},e_{a_*})=-D,\qquad
 Q_p(o_{a_*},o_{a_*})=D/\kappa_p\le2D .
\]
This is possible by \cref{eq:signenergy}. For each upper slot \(b\)
add a channel in the active residue copy. It is zero unless all
non-omitted selector coordinates other than \(z_b\) vanish.
Write \(z_b=(\alpha,v)\in V_b^*\oplus V_b\) and
\(\delta(z_b)=\e(\alpha(v))\). With the same common multiplier
\(M_j^{2/p}\) as before, put at the remaining labels the scalar
\begin{equation}\label{eq:aux}
 M_j^{2/p}(2/q_b)^{2/p}a_*\,\delta(z_b)
       \frac{\chi_A+\chi_{A'}}2 .
\end{equation}
Here the characters act on the physical core label \(y\in Y^*\).

Let \(w_b(\zeta_b)\) be the unnormalized Walsh sum of \(\delta\)
at \(\zeta_b\). We have \(w_b(\zeta_b)^2=q_b\) by the character
sum for a pair of dual vectors in \cref{sec:profile}. On the support
\(\zeta\in S_j\), the normalized row of \cref{eq:aux} is
\(\mathcal A_{M_j}\mathcal A_{2/q_b}\) applied to
\begin{equation}\label{eq:auxrow}
 \begin{cases}
 \ind{\zeta_b=0}e_{a_*},&\gamma=0,\ A+A',\\
 \bigl(w_b(\zeta_b)/q_b\bigr)o_{a_*},&\gamma=A,\ A',\\
 0,&\text{otherwise}.
 \end{cases}
\end{equation}
For the calculation, momentarily remove the scalar dilation. When
the two core characters disagree the entry is zero. When they agree
its anchored measure is \(e_{a_*}+\delta(z_b)\chi_A(y)o_{a_*}\).
Multiplying by \((1+\chi_{A+A'}(y))/2\) imposes agreement.
The sums in \(y\) leave just the four indicated core frequencies.
The sum in the free \(z_b\) gives either
\(q_b\ind{\zeta_b=0}\) or \(w_b(\zeta_b)\).
The remaining factor \(q_b/(2M_j)\), together with the scalar
dilation, gives exactly the two isometries displayed above.

Since \(A+A'\in\good\), on the regular set the channel contributes
\(-D\) in total if \(\zeta_b=0\) and vanishes otherwise. On the
irregular set its total contribution is at most \(4D/q_b\).
At zero core its energy is \(-D\ind{\zeta_b=0}\).
The histogram pairing after dilations by \(0<a\le b'\)
is bounded in absolute value by \(C_{\rm aux} a(b')^{p-1}\), where
\(C_{\rm aux}=C(a_*)a_*^2\), by \cref{eq:mixed}.

The order of the parameter choices matters. The core, \(D,a_*\)
and the constants \(C_{\rm core},C_{\rm aux}\) are already fixed. Choose the selector
width \(u\) so that \(4D\,4^{-u}\le E\). This bounds the total cost
on \(\irr\) of all auxiliary channels of an active copy, since
\(\sum_b q_b^{-1}\le4^{-u}\). Now increase the lower threshold on
\(R\) so that all requirements so far hold and
\begin{equation}\label{eq:histconstants}
                   8 C_{\rm core}/R\le E,\qquad 4 C_{\rm aux}/R\le D .
\end{equation}
None of these choices depends on \(s\). From now on all statements
apply to any \(R\) above that threshold.

\subsection{Mixtures of histograms}\label{sec:histograms}

For a fixed chart write \(u_i(\gamma,\zeta)\) for the tuple of all
normalized rows at stage \(i\), over all its channels and residue
copies, \emph{before} dilation by \(R^i\). Let
\(d_i(\gamma,\zeta)=Q_p(u_i(\gamma,\zeta),u_i(\gamma,\zeta))\).
We have proved
\begin{align}
 Q_p(\dil_{R^i}u_i,\dil_{R^l}u_l)
   &=\ind{i=l}R^{pi}E
    &&(\gamma\in\good,\ \zeta\text{ ordinary}),\label{eq:rowgood}\\
 \sum_{\gamma\in\irr}d_i(\gamma,\zeta)&\le0
    &&(\zeta\in S_j),\label{eq:rowbad}\\
 \sum_{\gamma\in\good}d_i(\gamma,\zeta)&\le0
    &&(\zeta\in S_j\text{ not ordinary}),\label{eq:rowfail}\\
 d_i(0,\zeta)&\le0 &&(\zeta\in S_j).\label{eq:rowzero}
\end{align}
For \cref{eq:rowfail} at least one upper slot vanishes, and its
contribution \(-D\) cancels the bound \(2|\good|E\) for the core
channels. For \cref{eq:rowgood} all auxiliary rows vanish, so
\cref{lem:highsolve} applies exactly as before. All rows vanish
outside \(S_j\). Moreover at a regular core frequency a nonzero
auxiliary row of slot \(b\) requires \(\zeta_b=0\).

One more estimate is needed because several stages can remain
together at the zero local word \((\gamma,\zeta)=(0,0)\).
In the full frequency space, the other coordinates can still be
nonzero. Put \(\Pi_i=u_i(0,0)\).
\begin{lemma}\label{lem:hist}
If each \(y_i\) is zero or has absolute value \(R^{-pi}\), then
\[
 Q_p\left(\sum_i y_i\dil_{R^i}\Pi_i,\,
           \sum_i y_i\dil_{R^i}\Pi_i\right)\le0 .
\]
\end{lemma}
\begin{proof}
There are \(P_j\) upper slots. Put
\(B_j=E+P_jD,\ C_j=2C_{\rm core}+P_j C_{\rm aux}\).
By the preceding bounds,
\[
 Q_p(\Pi_i,\Pi_i)\le-B_j,\quad
 |Q_p(\dil_a\Pi_i,\dil_b\Pi_l)|\le C_j a b^{p-1}
          \quad(0<a\le b),\qquad 4C_j/R\le B_j .
\]
Different residues use disjoint channels, so there is no factor
\(c_j\) in the mixed estimate. A diagonal term is at most
\(-B_j|y_i|\). For \(l>i\), the corresponding mixed term has
absolute value at most \(C_j |y_i| R^{-(l-i)}\).
Counting both orders, their sum for fixed \(i\) is bounded by
\(2 C_j|y_i|/(R-1)\le4C_j |y_i|/R\). The diagonal absorbs this by
\cref{eq:histconstants}.
\end{proof}

\section{Isolating a single stage}\label{sec:gates}

It remains to combine the local tables for the \(h\) stages.
At a regular core and an ordinary selector we want a sum over all
stages with the marker signs of \cref{sec:results}. When a test fails
at a nonzero local word, at most one stage will survive in the block.
At the zero word several stages can survive. The histogram bound in
\cref{lem:hist} will control their sum.

\subsection{The frequency variables and the tests}

Fix an integer \(n_*>0\), independently of \(s\), large enough that
\[
            P_*=N^{2n_*},\qquad R=P_*^{1/p}
\]
satisfy all the preceding requirements. For every chart \(j\)
and every multiplier \(c\in Y^\times\) take a separate block of
channels. Use \(V=Y\oplus Z\) with words \(\mu=(\beta,\zeta)\).
In the block with multiplier \(c\) the local table is evaluated in
frequency at
\[
                  c\cdot\mu=(c\beta,\zeta).
\]
The tests and the digit sums below use the original word \(\mu\).
It is important to distinguish the two.

Let \(M=\F^s\) and choose a bijection
\(\iota\colon\{0,\ldots,h-1\}\to M\). The markers will be the
\(g\in M^*\). Using fresh field symbols, choose binary fields \(B,L\) with linear
identifications
\[
                   B=M\oplus V,\qquad L=B\oplus M^* .
\]
No subfield relation between them is required. Write
\(a_i=(\iota(i),0)\in B,\ b(\mu)=(0,\mu)\in B\), and form the
elements of \(L\) given by
\[
 I(\mu)=(b(\mu),0),\qquad J_i(\mu)=(a_i b(\mu),0),\qquad
 \bar g=(0,g).
\]
The product in \(J_i\) is computed in \(B\). For \(\mu\ne0\)
the values \(J_i(\mu)\) are pairwise distinct, and an equality
\(J_i(\mu)+\bar g=J_l(\mu')+\bar g'\) always implies \(g=g'\).

Use the disjoint index set \(\test=Y\sqcup\{0,\ldots,s\}\).
For \(a\in Y\) and a selector slot \(b\), respectively, define the
binary linear maps on \(V\)
\begin{equation}\label{eq:tests}
 \begin{aligned}
 T_a(\mu)&=
 \begin{cases}
   (\beta,0),&ca\in\good,\\
   (\beta^2+a\beta,0),&ca\notin\good ,
 \end{cases}
 &
 T_b(\mu)&=
 \begin{cases}
   (0,\operatorname{pr}_b\zeta),& b\ge j,\\
   (\beta,0),& b<j .
 \end{cases}
 \end{aligned}
\end{equation}
Here \(\operatorname{pr}_b\) keeps slot \(b\) and zeros all others.
Put \(\theta_d(\mu)=I(T_d(\mu))\) for \(d\in\test\). A test
fails when \(\theta_d(\mu)=0\). Since the kernel of
\(\beta\mapsto\beta^2+a\beta\) is \(\{0,a\}\), the core test
at \(a\) fails precisely when
\[
            \beta=0\quad\text{or}\quad
                (\beta=a\text{ and }c\beta\notin\good).
\]
In particular, for fixed \((j,\mu)\) the entire set of failed tests
depends on \(c\) only through whether \(c\beta\) belongs to
\(\good\). For \(\zeta\in S_j\) all tests pass exactly when
\(c\beta\in\good\) and \(\zeta\) is ordinary. Outside \(S_j\)
the local rows are already zero.

\subsection{The scalar table giving the tests}

For a binary field \(F\) put \(\e_F(a)=\e(\Tr_F a)\). The elementary sum we need is
\begin{equation}\label{eq:gate}
 G_F(t,A,B)=\sum_{u,v\in F}\e_F(tuv+Au+Bv)
   =
 \begin{cases}
 |F|\e_F((A/t)B),&t\ne0,\\
 |F|^2\ind{A=B=0},&t=0 .
 \end{cases}
\end{equation}
Summation over \(u\) imposes \(tv=A\). At nonzero \(t\) the
magnitude is fixed. At \(t=0\) both linear coefficients must vanish
for the sum to survive.

Use digit pairs indexed by
\(\mathcal B=\{0,\ldots,h-1\}\times\{1,\ldots,n_*\}\) and put
\[
        X=M^*\oplus (Y^2)^{\mathcal B}\oplus(L^2)^{\test}.
\]
Write a frequency as \(x=(\eta,\xi,\omega)\), where
\(\omega_d=(\alpha_d,\delta_d)\). The full frequency space is
\(X\oplus V\). On each digit or test plane over a field \(F\) use the pairing
\(\Tr_F(x_1u_1+x_2u_2)\).
A physical label for \(X\) consists of \(\iota(i)\in M\), digit
pairs \(u\), and test pairs \(v\). The first component specifies
one stage \(i\). Set the scalar to zero unless all digit pairs
whose first index is less than \(i\) are zero. Every other digit
pair is free. This restriction has density \(P_*^{-i}\).

For a fixed chart the same local tables are used for every
multiplier. Fix one channel with stage tables \(H_i\colon V^*\to\R\).
For fixed \(i,u,v\) the formula
\begin{equation}\label{eq:offset}
 \begin{aligned}
 \mathcal L_{i,u,v}(\mu)
  ={}&\sum_{a\in\mathcal B}\Tr_Y(\beta u_{a1}u_{a2})\\
    &+\sum_{d\in\test}\Tr_L\bigl(\theta_d(\mu)v_{d1}v_{d2}
                       +I(\mu)v_{d1}+J_i(\mu)v_{d2}\bigr)
 \end{aligned}
\end{equation}
defines a binary functional on \(V\). At each permitted physical
label, for every \(z'\in V^*\), put the scalar \(R^i H_i(z')\)
at the last address
\begin{equation}\label{eq:microaddr}
              z=z'\circ(\mu\mapsto c\cdot\mu)+\mathcal L_{i,u,v}.
\end{equation}
This is an affine bijection of \(V^*\), since \(c\ne0\). In
particular we have prescribed a single scalar at each physical
label. The letter \(\mu\) in \cref{eq:offset,eq:microaddr} is
the argument of a functional, and is not a parameter of the table.

\subsection{Expansion and normalization}

Suppressing the chart and multiplier indices, define
\begin{equation}\label{eq:weights}
 \begin{aligned}
 D_i(\xi,\beta)&=
     \prod_{\substack{a=(l,b)\in\mathcal B\\l\ge i}}
            G_Y(\beta,\xi_{a1},\xi_{a2}),\\
 F_i(\omega,\mu)&=
      \prod_{d\in\test}
        G_L(\theta_d(\mu),\,\alpha_d+I(\mu),\,\delta_d+J_i(\mu)),\\
 w_i(x,\mu)&=|X|^{-1}\e(\eta(\iota(i)))D_i(\xi,\beta)F_i(\omega,\mu).
 \end{aligned}
\end{equation}
In these sums \(D_i\) denotes the digit factor, distinct from the
anchored point masses \(D_x\). The tuple of normalized rows from
this block is
\begin{equation}\label{eq:sumstages}
                 U_{j,c}(x,\mu)=
  \sum_i w_i(x,\mu)\,\dil_{R^i}u_i(c\beta,\zeta).
\end{equation}
Indeed the character at \(\mu\) of \cref{eq:microaddr} factors
as \(\e(z'(c\cdot\mu))\e(\mathcal L_{i,u,v}(\mu))\). The sum
in \(z'\), divided by \(|V|\), produces the local row in each
channel. Each frozen pair contributes one and the free sums are
exactly \cref{eq:gate}. This proves \cref{eq:sumstages} with the
single remaining denominator
\begin{equation}\label{eq:xsize}
                       |X|=hP_*^h |L|^{2|\test|}.
\end{equation}
The coefficients \(w_i\) are common to every channel of the block,
including all residue copies.

\subsection{What alignment forces}

For marker \(g\in M^*\) let \(y_g(x)\) add \(g\) to \(\eta\)
and \(\bar g\) to every \(\delta_d\), leaving all other words
unchanged. This is an affine automorphism of \(X\), the same in
every block. We describe both the passing and the failing sums.

\begin{lemma}\label{lem:passhigh}
Suppose \(y_g(x)=y_{g'}(x')\), the core \(c\beta\) is regular and
\(\zeta\) is ordinary on chart \(j\). Then
\[
 Q_p\bigl(U_{j,c}(x,\mu),U_{j,c}(x',\mu)\bigr)
                      = E |X|^{-1}\ind{g=g'} .
\]
\end{lemma}
\begin{proof}
Since \(\beta\ne0\), the digit factors agree at the two inputs and
\(D_i(\xi,\beta)^2=P_*^{h-i}\). All tests pass.
For fixed \(t\ne0\), a pair of factors in \cref{eq:gate} satisfies
\[
 G_L(t,A,\delta+b)\,G_L(t,A,\delta'+b)
       =|L|^2\e_L((A/t)(\delta+\delta')) .
\]
Thus the product \(F_i(\omega,\mu)F_i(\omega',\mu)\)
is independent of \(i\), even though each factor separately
involves \(J_i(\mu)\). By \cref{eq:rowgood} the desired pairing is
\(E\sum_i w_i(x,\mu)w_i(x',\mu)R^{pi}\).
Since \(D_i^2 R^{pi}=P_*^h\), all stage dependence in this sum
is in \(\e((\eta+\eta')(\iota(i)))\). It sums to zero for distinct
markers. If \(g=g'\), then \(x=x'\) and the product of the two test
factors is \(|L|^{2|\test|}\). The sum of the weights with \(R^{pi}\)
is then \(hP_*^h |L|^{2|\test|}/|X|^2=|X|^{-1}\).
\end{proof}

\begin{lemma}[Failed tests]\label{lem:failhigh}
Fix \(j\) and \(\mu\) with \(\zeta\in S_j\). Divide the multipliers
into two classes according to whether \(c\beta\in\good\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item Suppose a class has a failed test and \(\mu\ne0\).
For fixed \(x\) there are a stage \(i_*\) and a number \(a\ge0\)
such that for every multiplier in the class,
\(w_i(x,\mu)=0\) for \(i\ne i_*\) and \(w_{i_*}(x,\mu)^2=a\).
\item For the same multiplier, consider two inputs
\((x,\mu),(x',\mu')\) with \(y_g(x)=y_{g'}(x')\).
If there is a common failed test and at each input some coefficient
is nonzero, then \(\mu=\mu'\) and \(g=g'\).
\item At \(\mu=0\), for any \(c\), the energy of
\(U_{j,c}(x,0)\) is nonpositive.
\end{enumerate}
\end{lemma}
\begin{proof}
At a failed test \(d\), a nonzero coefficient requires
\begin{equation}\label{eq:locks}
                 \alpha_d=I(\mu),\qquad \delta_d=J_i(\mu)
\end{equation}
by \cref{eq:gate}. Within a class the set of failed tests is common,
and at \(\mu\ne0\) the second equality selects at most one stage.
The squared digit factor is independent of the multiplier. Each
failed factor is identical across the class, and each passing factor
has the same square. This proves (i), with an arbitrary stage and
square zero if nothing survives.

For (ii), the aligned inputs have equal \(\alpha_d\), so the first
equation gives \(\mu=\mu'\) by injectivity of \(I\). The second gives
\(J_i(\mu)+\bar g=J_l(\mu')+\bar g'\) for the two surviving stages.
The last component in \(L=B\oplus M^*\) gives \(g=g'\).

Finally at \(\mu=0\), each \(J_i(0)=0\) and the test product is
a common \(F_\circ\), possibly zero. Each remaining digit pair contributes
either zero or \(N^2\), so \(D_i(\xi,0)\) is zero or \(P_*^{h-i}\).
Put \(y_i=\e(\eta(\iota(i)))D_i(\xi,0)/P_*^h\). Then
\(w_i=(P_*^h F_\circ/|X|)y_i\) and each \(y_i\) is zero or has
absolute value \(P_*^{-i}=R^{-pi}\).
Apply \cref{lem:hist} to prove (iii).
\end{proof}

The exceptional set needed for counting is particularly simple.
In \(X\oplus V\) let
\begin{equation}\label{eq:rare}
 \mathcal B_{\rm exc}
    =\{(x,\mu):\alpha_d=I(\mu)\ \text{for some }d\in\test\}.
\end{equation}
Outside this set a failed test kills every coefficient of its block.
For fixed \(\mu,d\) the equation fixes one \(L\)-coordinate, so
\begin{equation}\label{eq:rare-count}
 h|\mathcal B_{\rm exc}|\le
 \frac{h(N+s+1)}{|L|}|X||V|\le(N+1)|X||V|,
\end{equation}
using \(|L|\ge h^2\) and \(s+1\le2^s=h\).
The same set works for all charts and multipliers.

\section{Completing the higher-exponent construction}\label{sec:highcount}

We apply \cref{lem:field} with \(X\) as in \cref{sec:gates},
with \(V=Y\oplus Z\) in place of its final word space, and with
the aligned words \(y_g(x)\) just defined. We take \(d=0\) in
that lemma. Our frequency space is \(F=X\oplus V\) and the maps
take values in \(\K^2\oplus V\). For each power of two \(K\) with
\(\log_2 K\ge\bits X+\bits V\), the resulting \(\kappa\) groups
satisfy
\begin{equation}\label{eq:hgroups}
           hK^2/8\le\kappa |X|\le hK^2.
\end{equation}

\subsection{Mixed pairings and projections}

Use the translated coordinates of \cref{eq:physical} for each
scalar channel, with the normalization for its projected space as
in \cref{lem:operations}(iii). First consider a shared nonzero
image between distinct groups using
the full output of the field lift. We have identical \(\mu\),
equal aligned words and different markers. The latter follows by
recovery of the group given the marker and the last word.
In a fixed block \((j,c)\), if \(\zeta\notin S_j\) all its rows
are zero. If all tests pass at a supported selector, the pairing
vanishes by \cref{lem:passhigh}. Otherwise a common failed test
precludes two nonzero rows by \cref{lem:failhigh}(ii). Hence the
full blocks realize \cref{eq:spectrum}.

Now retain both field components and the core coordinate \(\beta\)
in every channel. For the primary and reserve channels of chart \(j\)
also retain a linear projection of \(\zeta\) onto \(S_j\) that is
the identity there. The support property recovers \(\zeta\)
whenever a row is nonzero. In an auxiliary channel of slot \(b\)
discard \emph{all} of \(\zeta\). To justify this, take two nonzero
frequencies with nonzero rows and equal projected images. By
\cref{eq:sumstages} each such row has a summand with both a nonzero
coefficient and a nonzero local row. We know the aligned words
and the core words agree. If \(c\beta\notin\good\), a common
core test fails, namely the test indexed by \(\beta\). If
\(c\beta\in\good\), \cref{eq:auxrow,eq:sumstages} force
\(\zeta_b=\zeta'_b=0\), so the test for this upper slot fails at
both inputs. In either case \cref{lem:failhigh}(ii) recovers the
whole word. This verifies the condition in \cref{lem:operations}(iii).
Within each group even the first field component remains injective.

By \cref{eq:selcost}, for a fixed multiplier the cost is at most
\[
 K^2 N\sum_j c_j(2M_j+P_j)\le6 K^2 N|Z|.
\]
The factor \(N-1\) for the multipliers is a constant depending
only on \(p\).

\subsection{Summing the diagonal}

Let \(d(x,\mu)\) be the spectrum obtained by concatenating the
blocks. We claim
\begin{equation}\label{eq:hightarget}
 d(x,\mu)\le T\ind{\beta\ne0},\qquad
 T=\frac{|\good| E}{|X|}>0,
 \qquad\text{with equality off }\mathcal B_{\rm exc}.
\end{equation}
First suppose \(\beta\ne0\). As \(c\) runs over the field units,
\(c\beta\) runs once over \(Y\setminus\{0\}\). Fix a chart with
\(\zeta\in S_j\). If \(\zeta\) is ordinary, the multipliers taking
\(\beta\) to \(\good\) contribute exactly \(T\) in total by
\cref{lem:passhigh}. Otherwise those multipliers have a common
failed test. By \cref{lem:failhigh}(i) their contribution is
\[
              a R^{pi_*}\sum_{\gamma\in\good} d_{i_*}(\gamma,\zeta),
                 \qquad a\ge0 ,
\]
where \(a\) is the common square of the coefficients at the single
stage \(i_*\). The factor \(R^{pi_*}\) accounts for the dilation.
The sum is nonpositive by \cref{eq:rowfail}. Similarly, the
multipliers taking \(\beta\) to \(\irr\) contribute a nonnegative
multiple of a single-stage sum in \cref{eq:rowbad}, again
nonpositive. Off \(\mathcal B_{\rm exc}\) all these failed
contributions vanish. Exactly one chart is ordinary, proving
\cref{eq:hightarget} in this case.

If \(\beta=0,\ \zeta\ne0\), a core test fails and \(\mu\ne0\).
On each supported chart, stage isolation and \cref{eq:rowzero}
give a nonpositive contribution. Other charts contribute zero. At \(\mu=0\) use \cref{lem:failhigh}(iii).
In both cases all contributions vanish outside \(\mathcal B_{\rm exc}\).
The convention \(d(0,0)=0\) also respects \cref{eq:hightarget}.
This proves the claim.

\subsection{Repair and interpolation}

The target in \cref{eq:hightarget} omits the proper subspace
\(F_0=X\oplus\{0\}\oplus Z\). By \cref{lem:repair}(ii) we retain
\(\kappa |X||Z|\) points after repair, with common distance power
\(T|X|(N-1)|Z|=|\good|E(N-1)|Z|>0\). By
\cref{eq:rare-count,eq:hgroups} the repair costs at most
\[
  2\kappa|\mathcal B_{\rm exc}|
            \le 2(N+1)N K^2|Z| .
\]
Take \(C_*=6(N-1)N+2(N+1)N\). After padding, the dimension and
number of points satisfy
\begin{equation}\label{eq:highcount}
       n=C_*K^2|Z|,\qquad
       \kappa|X||Z|\ge \frac{hn}{8C_*}.
\end{equation}
At the first admissible value of \(K\) we have \(\log_2 n=O_p(h)\).
Indeed \(\bits V=\bits Y+\bits Z=O_p((s+1)^2)\), and
\[
 \bits X=s+2hn_*\bits Y+
         2(N+s+1)(2s+\bits V)=O_p(h)
\]
because \((s+1)^3=O(2^s)\). Each further bit of \(K\) quadruples
the dimension. Thus \cref{lem:count} applies with base two and,
after normalizing the common distance, proves \cref{thm:log}
for \(4k<p<4k+2,\ k\ge1\). Together with \cref{sec:lowcount}
this completes the lower-bound construction.

\appendix
\section{The matching upper bounds}\label{sec:upper}

We give proofs of the upper bounds of Alon and Pudl\'ak~\cite{AP}
and Ge, Xu and Zhou~\cite{GXZ} to make the growth classification
self-contained. We follow the strategy of \cite{GXZ} of imposing
moment constraints and approximating the coordinate contributions.
The version below uses finite signed measures, a fixed interpolation
formula and a trace estimate. No external upper bound is assumed in
the formal proof.

\begin{theorem}\label{thm:upper}
Let \(1\le p<\infty\) be real and let \(k\ge0\) and \(n\ge1\)
be integers. Then
\[
 \begin{aligned}
 e_p(n)&\le(2k+1)n+1 &&\text{if }4k+2\le p\le4k+4,\\
 e_p(n)&\le C_p n\log(2n) &&\text{if }4k<p<4k+2 .
 \end{aligned}
\]
Here \(C_p>0\) depends only on \(p\).
\end{theorem}

\subsection{Why the sign changes every two powers}

For a nonnegative integer \(d\), let \(\mathcal N_d\) be the subspace
of finitely supported signed measures annihilating the monomials
\(1,x,\ldots,x^d\). By \cref{eq:negative}, \(Q_p\) is nonnegative
on \(\mathcal N_0\) when \(0<p<2\). At \(p=2\) expansion of the
square gives, for \(\mu\in\mathcal N_0\),
\[
                  Q_2(\mu,\mu)=2\left(\int x\,\dd\mu(x)\right)^2.
\]
In particular this vanishes on \(\mathcal N_1\).

\begin{lemma}[Sign reversal]\label{lem:reverse}
Let \(p>0\) and \(\epsilon\in\{-1,1\}\). If
\(\epsilon Q_p\) is nonnegative on \(\mathcal N_d\), then
\(-\epsilon Q_{p+2}\) is nonnegative on \(\mathcal N_{d+1}\).
\end{lemma}
\begin{proof}
Write \(\mu=\sum_i c_i\delta_{x_i}\in\mathcal N_{d+1}\) and put
\(\rho_t=\sum_i c_i x_i\delta_{tx_i}\) for \(0\le t\le1\).
The moment of order \(l\) of \(\rho_t\) is \(t^l\) times that of
order \(l+1\) of \(\mu\), so \(\rho_t\in\mathcal N_d\).

To apply the sign hypothesis only to finite sums, integrate the
nonnegative expression
\(\epsilon Q_p(\sum_{i=1}^b\rho_{t_i},\sum_{i=1}^b\rho_{t_i})\)
over the unit \(b\)-cube. The result is
\[
 0\le b\epsilon\int_0^1 Q_p(\rho_t,\rho_t)\,\dd t
       + b(b-1)\epsilon\int_0^1\!\int_0^1
                            Q_p(\rho_s,\rho_t)\,\dd t\,\dd s .
\]
The integrands are continuous. Divide by \(b^2\) and let \(b\to\infty\)
to see that the signed double integral is nonnegative.

On the other hand,
\[
 \partial_s\partial_t|sx-ty|^{p+2}
             =-(p+2)(p+1)xy|sx-ty|^p .
\]
This holds also at \(sx=ty\) since \(p>0\).
Integrating the mixed derivative over the unit square gives the
four-corner difference
\(|x-y|^{p+2}-|x|^{p+2}-|y|^{p+2}\).
Sum with coefficients \(c_i c_j\) at \(x=x_i,y=x_j\).
The terms involving only \(x\) or only \(y\)
cancel by zero total mass, leaving
\[
 (p+2)(p+1)\int_0^1\!\int_0^1 Q_p(\rho_s,\rho_t)\,\dd t\,\dd s
             =-Q_{p+2}(\mu,\mu).
\]
This proves the reversal.
\end{proof}

Starting with \(0<p\le2\) on \(\mathcal N_0\) and applying the
lemma once gives the nonpositive sign for \(2<p\le4\) on
\(\mathcal N_1\). The direct formula for \(Q_2\) includes the
left endpoint. Applying the lemma in pairs now gives
\begin{equation}\label{eq:signs}
 \begin{aligned}
 Q_p(\mu,\mu)&\ge0 &&(4k<p\le4k+2,\quad\mu\in\mathcal N_{2k}),\\
 Q_p(\mu,\mu)&\le0 &&(4k+2\le p\le4k+4,\quad\mu\in\mathcal N_{2k+1}).
 \end{aligned}
\end{equation}

\subsection{The identity for equilateral sets}

Let \(x_1,\ldots,x_m\) be unit-equilateral points in \(\ell_p^n\).
For any real coefficients \(v_i\), set
\(\mu_j(v)=\sum_i v_i\delta_{x_{ij}}\). Then
\begin{equation}\label{eq:identity}
 \sum_{j=1}^n Q_p(\mu_j(v),\mu_j(v))
      =-\sum_{i\ne l}v_i v_l
      =\sum_i v_i^2-\left(\sum_i v_i\right)^2 .
\end{equation}
This is the only place where the equilateral condition enters the
linear algebra.

On the closed intervals impose the linear conditions
\[
          \sum_i v_i=0,\qquad
          \sum_i v_i x_{ij}^l=0\quad(1\le j\le n,\ 1\le l\le2k+1).
\]
All \(\mu_j(v)\) then belong to \(\mathcal N_{2k+1}\). By
\cref{eq:signs,eq:identity} we have \(\sum_i v_i^2\le0\), so the
kernel is zero. The number of equations is \(1+(2k+1)n\), proving
the first assertion of \cref{thm:upper}.

On the open intervals the sign is reversed, so the same test places
no restriction on the dimension. We instead seek a form which still
agrees with \(\sum_i v_i^2\) on a large subspace but has a small
trace on the whole space.

\subsection{Approximating one coordinate}

Fix \(4k<p<4k+2,\ p\ge1\), and put \(d=2k\).
For \(\epsilon>0\) we first find finitely many real nodes,
depending on \(p,d,\epsilon\), at which to approximate each point
mass \(\delta_x\) for \(|x|\le1\). The approximation should
match all moments through degree \(d\), with arbitrarily small
residual energy. The following local construction avoids any
uniformity issue about interpolation coefficients.

Let \(L_0,\ldots,L_d\) be the Lagrange polynomials for the nodes
\(0,\ldots,d\). For each \(a\in[-1,1]\), set
\begin{equation}\label{eq:lagrange}
  \nu_{a,x}=\delta_a+
             \sum_{j=0}^d(L_j(x)-L_j(a))\delta_j .
\end{equation}
On every polynomial of degree at most \(d\), this measure integrates
to the value at \(x\), by interpolation. The residual
\(\delta_x-\nu_{a,x}\) is therefore in \(\mathcal N_d\).
It vanishes at \(x=a\), and its energy is a continuous function of
\(x\), being a finite sum of products of continuous functions.
A neighborhood of \(a\) has residual energy at most \(\epsilon\).
By compactness finitely many such \(a\)'s suffice. The union of these
centers and the original nodes is one finite list for all \(x\).

A uniform error of \(\epsilon\) per coordinate would cost
\(n\epsilon\) in total. After translating one vertex to zero we
will have \(\sum_j|x_j|^p\le1\). We can therefore afford errors
proportional to \(|x_j|^p\), with an extra \(1/n\) to stop the
subdivision near zero. One copy of the list at each dyadic scale
will suffice.

\begin{lemma}\label{lem:mesh}
For each \(\epsilon>0\) and \(n\ge1\) there is a list \(y_1,\ldots,y_b\) of
\(b\le C_{p,\epsilon}\log(2n)\) nodes such that for every
\(|x|\le1\) there exist weights \(w_l(x)\) with
\[
 r_x=\delta_x-\sum_{l=1}^b w_l(x)\delta_{y_l}\in\mathcal N_d,\qquad
 Q_p(r_x,r_x)\le\epsilon\left(2^p|x|^p+1/n\right).
\]
\end{lemma}
\begin{proof}
Use copies of the finite list scaled by \(2^{-j}\) for
\(j=0,\ldots,\lfloor\log_2 n\rfloor+1\). For a given \(x\)
take the largest eligible \(j\) with \(2^j|x|\le1\). Apply the
preceding construction at \(2^jx\) and dilate back by \(2^{-j}\).
Moment cancellation is preserved and the energy is at most
\(\epsilon 2^{-jp}\). If \(j\) is the last index then
\(2^{-jp}\le1/n\) since \(p\ge1\). Otherwise maximality gives
\(2^{-j}<2|x|\). The list has the desired size.
\end{proof}

\subsection{A trace bound for the remaining dimensions}

\begin{proof}[Completion of the proof of \cref{thm:upper}]
Translate one point to zero. Each point then has
\(\sum_j|x_{ij}|^p\le1\), so in particular its coordinates belong
to \([-1,1]\). Apply \cref{lem:mesh} with
\(\epsilon=1/(2(2^p+1))\). Fix one choice of the weights and
residual for each scalar value occurring among the coordinates.
Form the bilinear form on \(\R^m\)
\[
 B(v,u)=\sum_{j=1}^n
     Q_p\left(\sum_i v_i r_{x_{ij}},\sum_i u_i r_{x_{ij}}\right).
\]
Each sum \(\sum_i v_i r_{x_{ij}}\) belongs to \(\mathcal N_d\).
Thus \(B\) is positive semidefinite by \cref{eq:signs}.
For every coordinate unit vector \(e_i\),
\[
 B(e_i,e_i)\le
  \epsilon\sum_{j=1}^n (2^p|x_{ij}|^p+1/n)\le1/2.
\]
Consider the linear map to \(\R^{1+nb}\) given by
\[
             L(v)=\left(\sum_i v_i,\
               \left(\sum_i v_i w_l(x_{ij})\right)_{j,l}\right).
\]
For \(v\in\ker L\) the approximating measures cancel at every
coordinate. Hence \(B(v,v)=\sum_i v_i^2\) by \cref{eq:identity}.

Complete an orthonormal basis of \(\ker L\) to an orthonormal
basis of \(\R^m\). The diagonal sum of \(B\) in this basis equals
its trace in the standard basis. The first \(\dim\ker L\) terms
are one and the others are nonnegative. We obtain
\[
          \dim\ker L\le\operatorname{tr} B\le m/2,\qquad
          m\le2\operatorname{rank} L\le2(1+nb).
\]
The second assertion follows from the size of the list in
\cref{lem:mesh}. The argument bounds every finite subset of an
equilateral set, hence also the set itself. In particular the possible
finite cardinalities have a maximum. This justifies the use of
\(e_p(n)\) throughout.
\end{proof}

\clearpage
\section{Formal statements and their proofs in Lean}\label{sec:lean}

The project \texttt{equilateral-sets-lean} (revision \texttt{a86334d})
proves the lower and upper bounds with
\href{https://lean-lang.org/}{Lean} and
\href{https://github.com/leanprover-community/mathlib4/tree/v4.37.0}{mathlib},
both at version 4.37.0. The shortest way to compare the formal
statements with the paper is to read \texttt{Equilateral/Paper.lean}.
The statements in that file use only types and operations from Lean
and mathlib. All theorem names below are in the namespace
\texttt{Equilateral}.

\begin{description}[font=\normalfont\ttfamily,leftmargin=1.3em,style=nextline]
\item[construct\_coordinates]
For each real \(p\) and natural \(k\) satisfying the hypotheses
of \cref{thm:log}, the conclusion supplies \(c>0\) and a threshold.
In every dimension beyond it there is a finite \emph{set} of
functions from \(\{0,\ldots,n-1\}\) to \(\R\) with the stated
cardinality bound and unit distance power.
\item[construct\_rational\_coordinates]
At \(p=1\) the entries, differences, absolute values and sums in
the distance equation all lie in \(\Q\).
\item[growth\_law]
A single function of the exponent and dimension satisfies the
maximum property and all the bounds in \cref{cor:growth}. The
underlying metric is the one on mathlib's \texttt{PiLp}.
The maximum is attained by a unit-equilateral set. Every competing
subset with any positive common distance is proved finite and
bounded by this maximum.
\end{description}

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}l l l@{}}
\toprule
\textbf{Argument} & \textbf{Location} & \textbf{Lean declaration}\\
\midrule
Orders of growth & \ref{cor:growth} & \texttt{logarithmic\_theta}, \texttt{linear\_theta}\\
Shared frequencies & \ref{lem:distance} & \texttt{walsh\_distance}\\
Filling a spectrum & \ref{lem:repair} & \texttt{HasSpectrum.complete}\\
Omitting a subspace & \ref{lem:repair} & \texttt{HasSpectrum.complete\_omitting}\\
Character example & \S\ref{sec:example} & \texttt{CharacterTables.example\_configuration}\\
Simultaneous zeros & \ref{lem:box} & \texttt{miranda\_rect}\\
Field lift & \ref{lem:field} & \texttt{FieldLift.ordinary}, \texttt{FieldLift.conditional}\\
Interpolation in dimension & \ref{lem:count} & \texttt{GeometricFamily.lowerBound}\\
Subquadratic rows & \ref{prop:profile} & \texttt{Lower.scalar\_profiles}\\
Local tables & \ref{prop:chart} & \texttt{Lower.profile\_chart}\\
Subquadratic count & \S\ref{sec:lowcount} & \texttt{Lower.ScalarFamily.logLowerBound}\\
Rational realization & \ref{prop:rational} & \texttt{HasConfig.rational}\\
Higher-exponent rows & \S\S\ref{sec:core}--\ref{sec:aux} & \texttt{Higher.available}\\
Pure dilates & \S\ref{sec:purescale} & \texttt{Higher.odd\_dilates}, \texttt{Higher.four\_site\_example}\\
Stage isolation & \S\ref{sec:gates} & \texttt{Higher.isolation\_available}\\
Higher-exponent count & \S\ref{sec:highcount} & \texttt{Higher.Available.logLowerBound}\\
Upper bounds & \ref{thm:upper} & \texttt{Upper.linear}, \texttt{Upper.logarithmic\_all}\\
\bottomrule
\end{tabular*}
\end{center}

The simultaneous zero argument uses the formal proof of Brouwer's
theorem from~\cite{Harfe}. Choosing a zero proves existence without
giving an algorithm for computing the coordinates.

The verification run of 17 December 2026 audited \(4{,}380\) declarations
across \(157\) modules. The only axioms used were propositional
extensionality, classical choice and quotient soundness. Lean, Nanoda
and Lean4Lean checked the exported proofs. To repeat the checks, run
\texttt{make~verify} at the project root. See \texttt{docs/verification.md}
for the report and \texttt{docs/proof-guide.md} for the correspondence
between numbered results and Lean declarations.

\clearpage
\section{Index of notation}\label{sec:index}

The space \(Z\) indexes tags below two and selectors above four.

\begin{center}
\small
\renewcommand{\arraystretch}{1.07}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}l l r@{}}
\toprule
\textbf{Both constructions} & \textbf{Meaning} & \textbf{Location}\\
\midrule
\(D_x,\ \dil_a,\ Q_p\) & Anchored point mass, dilation and distance form & \S\ref{sec:distance}\\
\(F,\ F^*,\ \mu_P(f)\) & Frequencies, labels and the Walsh row of a table & \eqref{eq:row}\\
\(J_a,\ d(f)\) & Injection for group \(a\) and the spectral diagonal & \eqref{eq:distance}\\
\(h,\ \kappa,\ K\) & Numbers of markers and groups, and lifting field size & \cref{lem:field}\\
\(y_g(x),\ t_g(z)\) & Aligned word and the word recovered conditionally & \S\ref{sec:aligned}\\
\(n,\ h\) & Dimension and stage count after padding & \eqref{eq:lowcount}, \eqref{eq:highcount}\\
\midrule
\multicolumn{3}{@{}l}{\textbf{The range \(\boldsymbol{1\le p<2}\)}}\\
\addlinespace[.2em]
\(Z,\ \beta,\ \rd_0,\ \rd_1\) & Tag space, tag, signed sum and lookup & \eqref{eq:reads}\\
\(S_i,\ Z_c,\ v_{i,c}\) & Stage mask, channel mask and resulting row & \eqref{eq:profile}\\
\(j(i,k),\ r_j,\ q_j\) & Highest differing digit and the two field sizes & \eqref{eq:levels}\\
\(n_i,\ H_i,\ a_i\) & Stage exponent, gain and radius & \eqref{eq:gains}\\
\(C_j\beta,\ L_j\beta\) & Padded prefix and history through the last failure & \S\ref{sec:history}\\
\(M_i^j,\ K_j,\ V(a,x)\) & Partial row, moment correction and contact & \eqref{eq:resetrow}, \eqref{eq:contact}\\
\(m_{ik},\ S_{ik},\ D^*_{ik}\) & Pairings from the main channel and both repairs & \S\ref{sec:diagonal}\\
\(W,\ \DD,\ \lambda=(a,s)\) & Field, quadratic extension and frequency in \(W^2\) & \cref{prop:chart}\\
\midrule
\multicolumn{3}{@{}l}{\textbf{The range \(\boldsymbol{4k<p<4k+2}\), \(\boldsymbol{k\ge1}\)}}\\
\addlinespace[.2em]
\(Y,\ N,\ \good,\ \irr\) & Core field, its size, regular and nonzero irregular sets & \S\ref{sec:planes}\\
\(\tau,\ E,\ R,\ \sigma_i\) & Regular row, its energy, scale ratio and adjusted row & \eqref{eq:regular}, \eqref{eq:highrow}\\
\(Z,\ \zeta,\ S_j,\ M_j\) & Selector space, selector, chart support and its size & \S\ref{sec:slots}\\
\(u_i,\ d_i\) & Local row and its energy before dilation & \S\ref{sec:histograms}\\
\(\mu=(\beta,\zeta),\ T_d\) & Local word before multiplication and test map & \eqref{eq:tests}\\
\(w_i,\ U_{j,c}\) & Stage coefficient and row of block \((j,c)\) & \eqref{eq:sumstages}\\
\bottomrule
\end{tabular*}
\end{center}

\pdfbookmark[1]{References}{bibliography}

\end{document}